%% file: main.tex
\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage[varbb]{newpxmath}
\usepackage{mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5 <6-8>rsfs7 <8->rsfs10}{}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=5.7in,textheight=8.7in,centering]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,50,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\crefformat{equation}{#2(#1)#3}
\Crefformat{equation}{#2(#1)#3}
\usepackage{etoolbox}
\makeatletter
\def\@settitle{\begin{center}\baselineskip17\p@\relax\normalfont\LARGE\bfseries\@title\end{center}}
\def\@setauthors{\vskip12\p@\begin{center}\normalfont\large\authors\par\vskip7\p@
  \normalfont\small\authoraffiliations\end{center}}
\def\@setabstracta{\ifvoid\abstractbox\else\skip@28\p@\advance\skip@-\lastskip
  \advance\skip@-\baselineskip\vskip\skip@\box\abstractbox\prevdepth\z@\fi}
\renewcommand\section{\@startsection{section}{1}{\z@}{2.2\linespacing\@plus.6\linespacing}{1.1\linespacing}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{1.6\linespacing\@plus.4\linespacing}{.8\linespacing}{\normalfont\large\bfseries}}
\def\@seccntformat#1{\csname the#1\endcsname\hskip.8em\relax}
\makeatother

\newcommand{\shortlastlinefill}{\setlength{\parfillskip}{0pt plus 0.75\textwidth}}
\shortlastlinefill
\makeatletter
\apptocmd{\@trivlist}{\shortlastlinefill}{}{\PackageWarning{main}{Could not patch trivlist}}
\makeatother

\apptocmd{\abstract}{\setlength{\parfillskip}{0pt plus 0.7\linewidth}}{}{\PackageWarning{main}{Could not patch abstract}}

\apptocmd{\thebibliography}{\raggedright}{}{\PackageWarning{main}{Could not patch thebibliography}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\begin{document}

\title{Close separable C$^*$-algebras need not be isomorphic}

\author{Sichen Wang}
\newcommand{\authoraffiliations}{%
\begin{tabular}{@{}r@{\quad}l@{}}
Shenzhen MSU-BIT University, Shenzhen, China&\texttt{wsc@smbu.edu.cn}\\
The Chinese University of Hong Kong, Shenzhen, China&\texttt{sichenwang@cuhk.edu.cn}
\end{tabular}}
\hypersetup{pdftitle={Close separable C*-algebras need not be isomorphic},pdfauthor={Sichen Wang}}


\begin{abstract}
\input{sections/abstract}
\end{abstract}

\maketitle

\input{sections/introduction}
\input{sections/deformation}
\input{sections/algebras}
\input{sections/prescribed-corner}
\input{sections/countable-invariant}
\input{sections/coronas}

\section*{AI Methodology Statement}
The author used ChatGPT and Codex from OpenAI and Claude Code from Anthropic to help organize and polish the exposition of this paper, based on the author's own drafts. The same tools assisted in surveying the related literature, in understanding the current state of research in this area, in flagging possible errors in draft proofs, and in suggesting simpler proofs of some statements. The author checked, revised, and finalized every statement, proof, and reference in the paper. The Lean formalization was written almost entirely by these tools. Lean checks its proofs, and the author checked that its definitions and theorem statements match those in the paper. The author takes full responsibility for the content of the submission.

\clearpage
\bibliographystyle{amsalpha}
\bibliography{bib/references}

\end{document}

%% file: sections/abstract.tex
We construct a separable simple exact C$^*$-algebra $\mathcal A$ such that every neighborhood of $\mathcal A$ in the Kadison--Kastler distance contains continuum many pairwise nonisomorphic C$^*$-algebras of the same kind. This gives a negative answer to the question whether sufficiently close separable C$^*$-algebras are isomorphic, which goes back to Kadison and Kastler in 1972, and shows that the positive answer for nuclear C$^*$-algebras does not extend to exact ones. These algebras also provide a counterexample to a rigidity conjecture of Vignati on corona algebras.

%% file: sections/introduction.tex
\section{Introduction}
\label{sec:introduction}

In 1972 Kadison and Kastler initiated the study of perturbations of operator algebras, with the expectation that conjugation by a unitary close to the identity is the only way to perturb an operator algebra, so that sufficiently close operator algebras on the same Hilbert space are unitarily equivalent \cite{Kadison1972}. The Kadison--Kastler distance $d_{\mathrm{KK}}(A,B)$ between operator algebras $A$ and $B$ on the same Hilbert space is the Hausdorff distance between their unit balls. For von Neumann algebras the expectation of Kadison and Kastler was first confirmed in many cases \cite{Christensen1977a,Christensen1977b,Christensen1980,Cameron2014}, and it holds for all von Neumann algebras with a common unit \cite[Theorem~1.1]{OpenAI2026a}. For C$^*$-algebras, Christensen, Sinclair, Smith, White and Winter proved that sufficiently close C$^*$-algebras are isomorphic when one of them is separable and nuclear, with a threshold on the distance that does not depend on the algebras \cite[Theorem~4.3]{Christensen2012}, and that on a separable Hilbert space such algebras are unitarily equivalent \cite[Theorem~B]{Christensen2012}.

Johnson constructed, for every $\varepsilon>0$, unitarily equivalent separable nuclear C$^*$-algebras at distance less than $\varepsilon$ for which every isomorphism between them moves some element of norm one by more than $1/70$ \cite{Johnson1982}. Thus close algebras can be unitarily equivalent without being conjugate by a unitary close to the identity. Choi and Christensen constructed C$^*$-algebras at arbitrarily small distance from a fixed C$^*$-algebra that are not isomorphic to it, although all of them are locally finite-dimensional and hence nuclear \cite{Choi1983}. Their algebras are not separable, so separability cannot be removed from the theorem of Christensen, Sinclair, Smith, White and Winter.

Accordingly, the conjecture of Kadison and Kastler for C$^*$-algebras is that sufficiently close separable C$^*$-algebras are isomorphic, or even unitarily equivalent \cite[\S1]{Cameron2014}. Christensen, Sinclair, Smith and White call this conjecture, together with its counterpart for von Neumann algebras, the most important question in the perturbation theory of operator algebras \cite[\S7]{ChristensenSinclairSmithWhite2010}, and they remark in a later paper that for pairs of separable C$^*$-algebras ``no examples are known of close algebras that are not isomorphic'' \cite[p.~53]{Christensen2013}. Farah notes in his ICM address that it is not known whether there are arbitrarily close separable C$^*$-algebras that are not isomorphic \cite[p.~32]{Farah2014}, and in their survey of corona rigidity Farah, Ghasemi, Vaccaro and Vignati list as open the question whether a single threshold on the distance forces isomorphism for all separable unital C$^*$-algebras, as it does in the nuclear case \cite[\S5.6]{Farah2025}. The stronger form of the conjecture fails, since there are arbitrarily close separable C$^*$-algebras that are not unitarily equivalent \cite[Theorem~1.1]{OpenAI2026b}, but the question of isomorphism has remained open.

This question can be posed uniformly, with one threshold for all algebras, or with a threshold that depends on the algebra. Is there an $\varepsilon>0$ such that any two separable C$^*$-algebras $A$ and $B$ on the same Hilbert space with $d_{\mathrm{KK}}(A,B)<\varepsilon$ are isomorphic? And if no single $\varepsilon$ works, is there for every separable C$^*$-algebra $A$ an $\varepsilon>0$, depending on $A$, such that every C$^*$-algebra $B$ on the same Hilbert space with $d_{\mathrm{KK}}(A,B)<\varepsilon$ is isomorphic to $A$? Vignati stated positive answers to these two questions as Conjecture~5.10(1) and~(2) \cite[Conjecture~5.10]{Vignati2022}.

We answer both questions in the negative, with algebras that are close even in the larger completely bounded Kadison--Kastler distance
\[
d^{\mathrm{cb}}_{\mathrm{KK}}(A,B)=\sup_{n\ge1}d_{\mathrm{KK}}\bigl(M_n(A),M_n(B)\bigr),
\]
where $M_n(A)$ and $M_n(B)$ act on the direct sum of $n$ copies of the Hilbert space \cite[p.~932]{Perera2014}.

\begin{theorem}
\label{thm:main}
There are a separable Hilbert space $H$ and a unital, separable, simple, exact C$^*$-algebra $\mathcal A\subset B(H)$ such that for every $\varepsilon>0$ there are continuum many pairwise nonisomorphic unital, separable, simple, exact C$^*$-algebras $\mathcal B\subset B(H)$ with $1_{\mathcal B}=1_{\mathcal A}$ and $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B)<\varepsilon$.
\end{theorem}

In particular, every Kadison--Kastler ball about $\mathcal A$ contains a separable C$^*$-algebra that is not isomorphic to $\mathcal A$, so both parts of Conjecture~5.10 are false. These algebras also give a counterexample to another conjecture of Vignati, on the rigidity of corona algebras (\Cref{cor:corona}). The number of isomorphism classes in \Cref{thm:main} is the largest possible, because a separable C$^*$-algebra on $H$ is generated by a sequence of operators on $H$, and there are only continuum many such sequences. Since a C$^*$-algebra sufficiently close to a separable nuclear C$^*$-algebra is isomorphic to it, $\mathcal A$ is not nuclear. Christensen, Sinclair, Smith and White asked for a class of separable nonnuclear C$^*$-algebras whose members are isomorphic to all sufficiently close C$^*$-algebras \cite[\S7]{ChristensenSinclairSmithWhite2010}. The algebra $\mathcal A$ shows that the unital separable simple exact nonnuclear C$^*$-algebras do not form such a class, and that even among simple algebras exactness cannot replace nuclearity in the theorem of Christensen, Sinclair, Smith, White and Winter.

Sufficiently close C$^*$-algebras have isomorphic ideal lattices \cite[Theorem~1.5]{Phillips1974a}, C$^*$-algebras at small completely bounded distance have isomorphic $K$-groups \cite[Proposition~2.4 and Remark~2.5]{Khoshkam1984}, and at completely bounded distance less than $1/42$ from $\mathcal A$ the algebras of \Cref{thm:main} even have the same scaled Cuntz semigroup as $\mathcal A$, an invariant built from the comparison of positive elements \cite[Theorem~3.10]{Perera2014}. The proof of \Cref{thm:main} uses instead the difference between the minimal and the maximal C$^*$-norms, which agree on the algebraic tensor product of a nuclear C$^*$-algebra with every C$^*$-algebra \cite[\S3.8]{BrownOzawa2008}. Between C$^*$-algebras, $\otimes$ denotes the minimal tensor product, with norm $\|\cdot\|_{\min}$, and $\otimes_{\max}$ the maximal one, with norm $\|\cdot\|_{\max}$. A C$^*$-algebra is exact if minimal tensor products with it preserve short exact sequences, and nuclear C$^*$-algebras are exact. The first step of the proof produces separable C$^*$-algebras that are close to one another and not isomorphic, but not simple, and the second builds simple algebras from them.

For the first step, let $G=\mathbb F_\infty$ be the free group on countably many generators and $\lambda$ its left regular representation on $\ell^2(G)$, which generates the reduced group C$^*$-algebra $C^*_r(G)$. We use unitary representations $\pi_t$ of $G$, $0\le t\le1/2$, of the kind constructed by Pytlik and Szwarc \cite{PytlikSzwarc1986}, with $\pi_0=\lambda$ and with $\pi_t(g)-\lambda(g)$ of finite rank for every $g\in G$. The unitaries $\lambda(g)\otimes\pi_t(g)$ generate copies $P_t$ of $C^*_r(G)$, and $P_t=W_tP_0W_t^*$ for unitaries $W_t$ with $\|W_t-1\|\le4t$ (\Cref{lem:deformation}; cf.~\cite{BurgerOzawaThom2013,OpenAI2026b}). The right translations of $G$ on the first tensor factor commute with every $P_t$, so $\|\sum_iy_iz_i\|\le\|\sum_iy_i\otimes z_i\|_{\max}$ for finite families of elements $y_i\in P_t$ and $z_i$ of the C$^*$-algebra generated by these translations. For $P_0$ the norm of every such sum $\sum_iy_iz_i$ equals $\|\sum_iy_i\otimes z_i\|_{\min}$, while for $0<t\le1/2$ some such sum has norm strictly larger than $\|\sum_iy_i\otimes z_i\|_{\min}$, which could not happen if $C^*_r(G)$ were nuclear (\Cref{lem:norm-comparison}; cf.~\cite[Lemmas~4.3--4.5]{OpenAI2026b}).

The norms of the operators $\sum_iy_iz_i$ depend on the position of $P_t$ relative to the fixed right translations, whereas the algebras $P_t$ themselves are all isomorphic. To obtain nonisomorphic algebras, we add the common ideal $I=C^*_r(G)\otimes\mathcal K(\ell^2(G)\otimes H_0)$, with $H_0$ separable and infinite-dimensional, and put $F_t=I+P_t\otimes1_{H_0}$. Without the factor $H_0$ the algebras $F_t$ would all coincide, because $\lambda(g)\otimes\pi_t(g)$ and $\lambda(g)\otimes\lambda(g)$ agree modulo $C^*_r(G)\otimes\mathcal K(\ell^2(G))$. Every isomorphism $F_0\to F_t$ maps $I$, the only nonzero proper ideal of either algebra, onto itself, and so maps approximate units of $I$ to approximate units of $I$. The ideal $I$ has an approximate unit of projections that compress $P_0\otimes1_{H_0}$ into copies of the matrix algebras $M_n$ inside $I$, and all the algebras $F_t$ commute with the right translations. Using the nuclearity of $M_n$ and this approximate unit, and then dividing out the compact operators on $H_0$, we show that an isomorphism $F_0\to F_t$ would give $\|\sum_iy_iz_i\|\le\|\sum_iy_i\otimes z_i\|_{\min}$ also for the sums formed with elements of $P_t$, contrary to \Cref{lem:norm-comparison} if $t>0$. Hence $F_t\not\cong F_0$ for $0<t\le1/2$ (\Cref{prop:not-isomorphic}), although conjugation by $W_t\otimes1_{H_0}$ on $P_0\otimes1_{H_0}$, together with the identity on $I$, gives $d^{\mathrm{cb}}_{\mathrm{KK}}(F_0,F_t)\le16t$ (\Cref{prop:close} and \Cref{rem:approximation}).

Since a simple algebra has no nonzero proper ideal, the second step distinguishes algebras by counting instead, as in Ozawa's proof that there is no separable universal $\mathrm{II}_1$ factor \cite[Theorem~2]{Ozawa2004}. A separable unital C$^*$-algebra $A$ has only countably many corners $qAq$, $q$ a projection in $A$, up to isomorphism, because projections at distance less than $1$ are unitarily equivalent. We fix a nonzero separable unital exact C$^*$-algebra $E$ and construct, for every C$^*$-subalgebra $D$ of $E$ that contains the unit of $E$, a unital, separable, simple, exact C$^*$-algebra $S(D)$ such that $D$ is isomorphic to a corner of $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, where $C^*_r(\Gamma)^{\mathrm{op}}$ is the opposite algebra of the reduced group C$^*$-algebra of $\Gamma=\mathrm{SL}_3(\mathbb Z)$ (\Cref{prop:prescribed-corner}). Since $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ is again separable and unital, each isomorphism class of algebras $S(D)$ arises from only countably many isomorphism classes of $D$.

The corner comes from the Kazhdan projection of the full group C$^*$-algebra $C^*(\Gamma)$. This projection exists because $\Gamma$ has property (T) \cite{Kazhdan1967}, and it acts in every unitary representation of $\Gamma$ as the projection onto the invariant vectors \cite{AkemannWalter1981}. Under the representation $g\mapsto u_g\otimes(u_g^*)^{\mathrm{op}}$ of $\Gamma$ in $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, where the $u_g$ are the canonical unitaries of $C^*_r(\Gamma)$, the Kazhdan projection is mapped to a nonzero projection $p$ whose image in the minimal tensor product is $0$. For infinite discrete subgroups with property (T) of connected simple Lie groups of real rank one, Skandalis used the analogous projection to show that the kernel of the map from the maximal onto the minimal tensor product has nonzero $K_0$-group \cite[proof of Corollary~4.5]{Skandalis1988}. Since the canonical trace is the unique tracial state of $C^*_r(\Gamma)$ \cite[Theorem~1]{BekkaCowlingDeLaHarpe1994}, the compression $pxp$ of every element $x$ of $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ is a scalar multiple of $p$, and for every nonzero unital C$^*$-algebra $C$ the image of $p$ in $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ cuts out a corner isomorphic to $C$ (\Cref{lem:kazhdan-corner}).

The algebra $S(D)$ is an inductive limit of matrix algebras over $D\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$, where the Cuntz algebra $\mathcal O_2$ and the compact operators $\mathcal K$ act on $\ell^2(\mathbb N)$. Its connecting maps are $x\mapsto\mathrm{diag}(x,\psi(x))$, with $\psi$ applied entrywise, for one fixed unital embedding $\psi$ of $E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$ into its subalgebra $1\otimes\mathcal O_2\otimes1$. Such an embedding exists by a theorem of Kirchberg and Phillips \cite[Theorem~2.8]{KirchbergPhillips2000}, because this algebra is separable, unital and exact, $C^*_r(\Gamma)$ being exact \cite{GuentnerHigsonWeinberger2005}. This embedding is where the construction needs exactness.

The second summand makes $S(D)$ simple, because $\psi$ is injective and takes values in the simple subalgebra $1\otimes\mathcal O_2\otimes1$, which contains the unit. \Cref{lem:kazhdan-corner}, together with a compression by a rank-one projection in $\mathcal K$, shows that the maximal tensor product of the first stage with $C^*_r(\Gamma)^{\mathrm{op}}$ contains a projection that is $0$ in the minimal tensor product and cuts out a corner isomorphic to $D$. Since $\mathcal O_2$ is nuclear, the second summand, tensored with the identity of $C^*_r(\Gamma)^{\mathrm{op}}$, factors through the minimal tensor product and maps this projection to $0$, so the corner is the same at every stage. As $\psi$ does not depend on $D$, the algebras $S(D)$ are unital subalgebras of $S(E)$, and if a linear bijection $D_1\to D_2$ and its inverse are within $\varepsilon$ of the inclusions into $E$ in completely bounded norm, then $d^{\mathrm{cb}}_{\mathrm{KK}}(S(D_1),S(D_2))\le2\varepsilon$ (\Cref{prop:prescribed-corner}(3)).

To prove \Cref{thm:main}, we use the algebras $F_t$ to encode each $\alpha\in\{0,1\}^{\mathbb N}$ in a unital C$^*$-subalgebra $D_\alpha$ of a single separable exact algebra $E$. Let $X$ be the one-point compactification of the disjoint union of pairwise nonhomeomorphic compact connected metrizable spaces $X_n$, $n\ge1$, each with more than one point, put $t_n=2^{-n-3}$, and let $D_\alpha$ be the algebra of continuous functions on $X$ that have a scalar value at infinity and take values in $F_{\alpha_nt_n}$ on $X_n$. Since the algebras $F_t$ have trivial center, an isomorphism $D_\alpha\to D_\beta$ induces a homeomorphism of $X$ together with isomorphisms between the fibers at corresponding points, and the homeomorphism maps each $X_n$ onto itself, because the $X_n$ are the connected components of $X$ with more than one point and no two of them are homeomorphic. As $F_t\not\cong F_0$ for $t>0$, the algebras $D_\alpha$ are pairwise nonisomorphic. By the countability of corners, a given C$^*$-algebra is isomorphic to $S(D_\alpha)$ for at most countably many $\alpha$. When $\alpha$ vanishes on a long initial segment, the bijections of \Cref{prop:close}, applied pointwise, show that $D_\alpha$ is close to $D_{\mathbf 0}$ in the sense of \Cref{prop:prescribed-corner}(3), where $\mathbf 0$ is the zero sequence (\Cref{lem:encoding}). Every $d^{\mathrm{cb}}_{\mathrm{KK}}$-ball about $\mathcal A=S(D_{\mathbf 0})$ therefore contains algebras $S(D_\alpha)$ from continuum many isomorphism classes, which proves \Cref{thm:main}.

Vignati stated Conjecture~5.10 in his study of the rigidity of corona algebras \cite[\S5]{Vignati2022}, and \Cref{thm:main} also refutes a conjecture of that study about the coronas themselves. For a C$^*$-algebra $A$, let $M(A)$ be its multiplier algebra and $\mathcal Q(A)=M(A)/A$ its corona algebra, with quotient map $x\mapsto\dot x$. The prototype of a corona is the Calkin algebra $B(\ell^2(\mathbb N))/\mathcal K(\ell^2(\mathbb N))$, the corona of the compact operators. Under the continuum hypothesis the Calkin algebra has outer automorphisms \cite[Theorem~2.4]{PhillipsWeaver2007}, whereas under Todor\v{c}evi\'c's Open Coloring Axiom (OCA) all its automorphisms are inner \cite[Theorem~1]{Farah2011}. Vignati proved that under OCA and Martin's axiom for $\aleph_1$ dense sets (MA$_{\aleph_1}$) every isomorphism $\Psi\colon\mathcal Q(A)\to\mathcal Q(B)$ between coronas of separable C$^*$-algebras is topologically trivial \cite[Theorem~B]{Vignati2022}. This means that the pairs $(x,y)$ in the product of the unit balls of $M(A)$ and $M(B)$ with $\Psi(\dot x)=\dot y$ form a Borel set for the product of the strict topologies \cite[Definitions~1.1 and~2.2]{Vignati2022}, where the strict topology on $M(A)$ is given by the seminorms $x\mapsto\|xc\|$ and $x\mapsto\|cx\|$ for $c\in A$. Coskey and Farah had introduced the analogous condition for automorphisms of coronas and shown that an automorphism of the Calkin algebra satisfies it exactly when it is inner \cite[Definition~1.1 and Lemma~7.2]{CoskeyFarah2014}.

Vignati also introduced algebraic triviality, a notion under which an isomorphism of coronas comes from the algebras themselves, and called two coronas algebraically isomorphic if there is an algebraically trivial isomorphism between them \cite[Definition~2.3]{Vignati2022}. Algebraically trivial isomorphisms, recalled in \Cref{sec:coronas}, are topologically trivial for coronas of separable C$^*$-algebras \cite[Theorem~2.5]{Vignati2022}. For unital C$^*$-algebras $A_n$, the $c_0$-direct sum $\bigoplus_nA_n$ consists of the sequences $(a_n)$ with $a_n\in A_n$ and $\|a_n\|\to0$, its multiplier algebra is the bounded product $\prod_nA_n$, and its corona is the reduced product $\prod_nA_n/\bigoplus_nA_n$. If the unital algebras $A_n$ and $B_n$ are nonzero and have no central projections other than $0$ and $1$, an isomorphism of $\prod_nA_n/\bigoplus_nA_n$ onto $\prod_nB_n/\bigoplus_nB_n$ is algebraically trivial exactly when it is induced by isomorphisms of $A_n$ onto $B_{f(n)}$, for all large $n$, along a bijection $f$ between cofinite sets of indices \cite[Proposition~5.3]{Vignati2022}.

Vignati conjectured that OCA and MA$_{\aleph_1}$ imply both that every isomorphism between coronas of separable C$^*$-algebras is algebraically trivial \cite[Conjecture~5.1]{Vignati2022} and that isomorphic coronas of separable C$^*$-algebras are algebraically isomorphic \cite[Conjecture~5.2]{Vignati2022}. Alekseev, Farah and Thom refuted Conjecture~5.1 with an automorphism that is not algebraically trivial \cite[Theorem~F]{Alekseev2026}. This does not affect Conjecture~5.2, which asks only for the existence of one algebraically trivial isomorphism. McKenney and Vignati proved Conjecture~5.2 for $c_0$-direct sums of unital separable simple AF algebras and for those of unital Kirchberg algebras satisfying the UCT \cite[Corollaries~7.3 and~7.5]{McKenney2021}. By \Cref{thm:main} there are algebras $\mathcal B_n\not\cong\mathcal A$ with $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B_n)\to0$, and we compare the reduced products of the $\mathcal B_n$ and of copies of $\mathcal A$.

\begin{corollary}
\label[corollary]{cor:corona}
There are unital, separable, simple, exact C$^*$-algebras $\mathcal A$ and $\mathcal B_n$ $(n\ge1)$ on a separable Hilbert space such that $\mathcal B_n\not\cong\mathcal A$ for every $n$, $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B_n)\to0$, and the coronas $\mathcal Q(\bigoplus_n\mathcal A)$ and $\mathcal Q(\bigoplus_n\mathcal B_n)$ of the $c_0$-direct sums are isomorphic by a topologically trivial isomorphism but are not algebraically isomorphic.
\end{corollary}

The isomorphism that we construct identifies the class of a bounded sequence $(a_n)$ in $\prod_n\mathcal A$ with the class of a bounded sequence $(b_n)$ in $\prod_n\mathcal B_n$ exactly when $\|a_n-b_n\|\to0$ (see \Cref{eq:corona-graph}), while an algebraically trivial isomorphism would be induced by isomorphisms of $\mathcal A$ onto algebras $\mathcal B_n$, and there are none. \Cref{cor:corona} is proved in ZFC, so it is a counterexample to Conjecture~5.2 in every model of ZFC + OCA + MA$_{\aleph_1}$.

Vignati asked whether, within a class of unital separable C$^*$-algebras, approximate isomorphisms with sufficiently small error force isomorphism \cite[Question~5.8]{Vignati2022}. For the approximate isomorphisms of McKenney and Vignati, which we use and recall in \Cref{def:approximate-isomorphism}, this is their question (Q2) \cite[Definition~3.1 and (Q2) after Conjecture~3.3]{McKenney2021}. Choosing for each element of norm one of $\mathcal A$ a nearby contraction of $\mathcal B_n$ and extending radially gives approximate isomorphisms $\mathcal A\to\mathcal B_n$ with errors tending to $0$ (\Cref{lem:radial}), although no $\mathcal B_n$ is isomorphic to $\mathcal A$, so the answer is negative for unital separable simple exact C$^*$-algebras. Vignati showed that, for a class of separable unital C$^*$-algebras without central projections other than $0$ and $1$, a positive answer to Question~5.8 is equivalent to the condition that any two reduced products of algebras in the class are algebraically isomorphic whenever they are isomorphic by a topologically trivial isomorphism \cite[Theorem~5.9]{Vignati2022}. The reduced products in \Cref{cor:corona} violate this condition.

Every theorem, corollary, proposition and lemma of this paper has also been formalized in Lean~4 with Mathlib, where results from published papers and books, listed in the repository, serve as axioms. The code is available at \url{https://github.com/sichen-wang/close-separable-cstar-algebras-lean}, with a table matching each statement to its Lean counterpart.

%% file: sections/deformation.tex
\section{A deformation of the regular representation}
\label{sec:deformation}

Following \cite[Sections~3 and~4]{OpenAI2026b}, we construct copies $P_t$, $0\le t\le 1/2$, of the reduced group C$^*$-algebra of the free group $\mathbb F_\infty$, each conjugate to $P_0$ by a unitary within $4t$ of $1$. For $P_0$, every sum of products of its elements with right translations of the group has the same norm as the corresponding sum in the minimal tensor product. For $t>0$, however small, some such sum formed with elements of $P_t$ has a larger norm.

Let $G=\mathbb F_\infty$ be the free group on countably many generators $s_1,s_2,\dots$, with identity $e$, and let $|g|$ denote the length of the reduced word of $g\in G$. On $\ell^2(G)$, with standard basis $(\delta_h)_{h\in G}$, the left regular representation $\lambda$ is given by $\lambda(g)\delta_h=\delta_{gh}$, and $C^*_r(G)$ is the C$^*$-algebra generated by $\lambda(G)$. Haagerup proved that for $0<t<1$ the function $g\mapsto t^{|g|}$ is positive definite on every finitely generated free group \cite[Lemma~1.2]{Haagerup1979}, and Pytlik and Szwarc realized it on free groups of arbitrary rank as the coefficient at $\delta_e$ of unitary representations that differ from $\lambda$ by finite-rank operators \cite[Theorem~1 and \S2.4]{PytlikSzwarc1986}. Burger, Ozawa and Thom showed that these representations tend to $\lambda$ uniformly on $G$ as $t$ tends to $0$ \cite[Theorem~4.6]{BurgerOzawaThom2013}. The following lemma, whose proof we include, provides such a representation $\pi_t$ together with a unitary close to $1$ that conjugates $\lambda(g)\otimes\lambda(g)$ to $\lambda(g)\otimes\pi_t(g)$ for every $g\in G$.

\begin{lemma}[cf.~{\cite[Lemmas~3.1 and~4.2]{OpenAI2026b}}]
\label[lemma]{lem:deformation}
Let $0<t\le1/2$. There is a unitary representation $\pi_t$ of $G$ on $\ell^2(G)$ such that
\begin{enumerate}
\item $\langle\pi_t(s_i)\delta_e,\delta_e\rangle=t$ for every $i$;
\item $\pi_t(g)-\lambda(g)$ has finite rank for every $g\in G$.
\end{enumerate}
Moreover, the unitary $W_t$ on $\ell^2(G)\otimes\ell^2(G)$ defined by $W_t(\delta_h\otimes\zeta)=\delta_h\otimes\pi_t(h)\lambda(h)^*\zeta$ for $h\in G$ and $\zeta\in\ell^2(G)$ satisfies
\[
W_t\bigl(\lambda(g)\otimes\lambda(g)\bigr)W_t^*=\lambda(g)\otimes\pi_t(g)\quad(g\in G)
\qquad\text{and}\qquad
\|W_t-1\|\le4t.
\]
\end{lemma}

\begin{proof}
We define $\pi_t(s_i)$ as $\lambda(s_i)$ followed by a rotation in the plane spanned by $\delta_e$ and $\delta_{s_i}$. Then $\pi_t(g)\lambda(g)^*$ is a product of $|g|$ rotations of the same kind, one for each letter of the reduced word of $g$, and $W_t$ acts on $\delta_g\otimes\ell^2(G)$ as this product. The bound on $W_t$ therefore needs a bound on $\|\pi_t(g)\lambda(g)^*-1\|$ independent of $|g|$, whereas adding the distances of the individual rotations from $1$ gives a bound proportional to $|g|$. We obtain such a bound from the matrix of the product on the span of the basis vectors indexed by the prefixes of the word. Its entries on the $k$-th diagonal above the main diagonal are at most $t^k$ in absolute value.

Put $r=(1-t^2)^{1/2}$. For distinct $a,b\in G$ let $J_{a,b}$ be the unitary on $\ell^2(G)$ that is the identity on the orthogonal complement of $\delta_a$ and $\delta_b$ and has the matrix
\[
\begin{pmatrix} r & t\\ -t & r\end{pmatrix}
\]
in the basis $(\delta_a,\delta_b)$ of their span. Since $G$ is free, there is a unitary representation $\pi_t$ of $G$ with $\pi_t(s_i)=J_{e,s_i}\lambda(s_i)$ for every $i$. For the inverses of the generators, and later for products of letters, we use the identities $J_{b,a}=J_{a,b}^*$ and $\lambda(h)J_{a,b}\lambda(h)^*=J_{ha,hb}$, $h\in G$. Taking adjoints in $\pi_t(s_i)=J_{e,s_i}\lambda(s_i)$ and applying these identities, we obtain $\pi_t(s_i^{-1})=\lambda(s_i^{-1})J_{s_i,e}=J_{e,s_i^{-1}}\lambda(s_i^{-1})$. Thus $\pi_t(a)\lambda(a)^*=J_{e,a}$ for every letter $a$, that is, for every generator and every inverse of a generator.

Let $e=g_0,g_1,\dots,g_l=g$ be the prefixes of the reduced word of $g$, so that $|g_j|=j$ and $g_{j-1}^{-1}g_j$ is a letter. Applying the formula for the letter $g_{j-1}^{-1}g_j$ and conjugating its rotation by $\lambda(g_{j-1})$, we obtain
\[
\pi_t(g_j)\lambda(g_j)^*
=\pi_t(g_{j-1})J_{e,g_{j-1}^{-1}g_j}\lambda(g_{j-1})^*
=\pi_t(g_{j-1})\lambda(g_{j-1})^*J_{g_{j-1},g_j},
\]
and by induction on $j$
\[
\pi_t(g_j)\lambda(g_j)^*=J_{g_0,g_1}J_{g_1,g_2}\cdots J_{g_{j-1},g_j}\qquad(0\le j\le l).
\]
We write $R_j$ for this product, so that $R_0=1$, and $R=R_l=\pi_t(g)\lambda(g)^*$. Each factor $J_{g_{j-1},g_j}$, and hence $R$, is the identity on the orthogonal complement of the span of $\delta_{g_0},\dots,\delta_{g_l}$ and maps this span into itself. It follows that $\pi_t(g)-\lambda(g)=(R-1)\lambda(g)$ has finite rank, which is (2).

To compute the columns of $R$, put $\xi_{g_j}=\pi_t(g_j)\delta_e$ for $0\le j\le l$. Since $\delta_e=\lambda(g_j)^*\delta_{g_j}$, we have $\xi_{g_j}=R_j\delta_{g_j}$. In particular $\xi_e=\delta_e$, and $\xi_g=R\delta_g$ is the last column of $R$. For $1\le j\le l$, every factor to the right of $J_{g_{j-1},g_j}$ in $R$ fixes $\delta_{g_{j-1}}$, so $R\delta_{g_{j-1}}=R_j\delta_{g_{j-1}}$. In $R_j=R_{j-1}J_{g_{j-1},g_j}$, the first factor $R_{j-1}$ maps $\delta_{g_{j-1}}$ to $\xi_{g_{j-1}}$ and fixes $\delta_{g_j}$. Applying it to the images $r\delta_{g_{j-1}}-t\delta_{g_j}$ and $t\delta_{g_{j-1}}+r\delta_{g_j}$ of $\delta_{g_{j-1}}$ and $\delta_{g_j}$ under $J_{g_{j-1},g_j}$, we obtain
\[
R\delta_{g_{j-1}}=r\,\xi_{g_{j-1}}-t\,\delta_{g_j},
\qquad
\xi_{g_j}=t\,\xi_{g_{j-1}}+r\,\delta_{g_j}.
\]
Starting from $\xi_e=\delta_e$, the second formula gives by induction
\[
\xi_{g_j}=t^j\delta_e+r\sum_{i=1}^jt^{j-i}\delta_{g_i}.
\]
For $j=l$, the coefficient of $\xi_g$ at $\delta_e$ is $\langle\pi_t(g)\delta_e,\delta_e\rangle=t^{|g|}$, which for $g=s_i$ is (1).

To bound $R-1$ we may assume $l\ge1$, since $R=1$ for $l=0$. Inserting the expansion of the vectors $\xi_{g_j}$ into the columns $R\delta_{g_{j-1}}=r\,\xi_{g_{j-1}}-t\,\delta_{g_j}$, $1\le j\le l$, and $R\delta_g=\xi_g$, we see that the matrix of $R$ in the basis $\delta_{g_0},\dots,\delta_{g_l}$ has diagonal entries $r$ at both ends and $r^2$ in between, entries $-t$ on the first diagonal below the main diagonal and $0$ further below, and entries of absolute value at most $t^k$ on the $k$-th diagonal above the main diagonal. A matrix supported on a single diagonal has norm equal to the largest absolute value of its entries, so $R-1$ can be estimated diagonal by diagonal. As $1-r\le1-r^2=t^2$, this gives
\[
\|R-1\|\le t^2+t+\sum_{k\ge1}t^k=t^2+t+\frac{t}{1-t}\le4t,
\]
the last inequality because $t\le1/2$.

Finally, $W_t$ is the direct sum of the unitaries $\pi_t(h)\lambda(h)^*$ on the subspaces $\delta_h\otimes\ell^2(G)$, so it is unitary and $\|W_t-1\|=\sup_h\|\pi_t(h)\lambda(h)^*-1\|\le4t$. Moreover, $W_t(\lambda(g)\otimes\lambda(g))=(\lambda(g)\otimes\pi_t(g))W_t$, because both operators map $\delta_h\otimes\zeta$ to $\delta_{gh}\otimes\pi_t(gh)\lambda(h)^*\zeta$.
\end{proof}

From now on $\pi_t$ denotes the representation constructed in the proof of \Cref{lem:deformation}, and we put $\pi_0=\lambda$ and $W_0=1$. For $0\le t\le1/2$ let
\[
P_t=C^*\bigl(\lambda(g)\otimes\pi_t(g):g\in G\bigr)\subset B\bigl(\ell^2(G)\otimes\ell^2(G)\bigr).
\]
By \Cref{lem:deformation}, $W_tP_0W_t^*=P_t$, so all these algebras are isomorphic to $P_0$. To identify $P_0$ with $C^*_r(G)$, we conjugate each $\lambda(g)\otimes\lambda(g)$ to $1\otimes\lambda(g)$ by the unitary $V$ on $\ell^2(G)\otimes\ell^2(G)$ defined by $V(\zeta\otimes\delta_h)=\lambda(h)^*\zeta\otimes\delta_h$. Indeed, $V(\lambda(g)\otimes\lambda(g))$ and $(1\otimes\lambda(g))V$ both map $\zeta\otimes\delta_h$ to $\lambda(h)^*\zeta\otimes\delta_{gh}$. Thus $VP_0V^*=1\otimes C^*_r(G)$, and $VyV^*=1\otimes\sigma(y)$ defines an isomorphism $\sigma\colon P_0\to C^*_r(G)$. Every $P_t$ is therefore isomorphic to $C^*_r(G)$, which is simple by \cite[Theorem~I]{DeLaHarpeSkandalis1986} with $\mathbb C$ as the coefficient algebra, the case of the free group on two generators being Powers' theorem \cite{Powers1975}.

Let $\rho$ be the right regular representation, $\rho(g)\delta_h=\delta_{hg^{-1}}$. Since $\rho(G)$ commutes with $\lambda(G)$, the operators $\rho(g)\otimes1$ on $\ell^2(G)\otimes\ell^2(G)$ commute with every $P_t$. Hence, for $y_i\in P_t$ and $z_i\in C^*(\rho(G)\otimes1)$, the norm of the operator $\sum_iy_iz_i$ is at most the norm of $\sum_iy_i\otimes z_i$ in the maximal tensor product of the two algebras. The next lemma shows that for $t>0$ the norm of $\sum_iy_iz_i$ can exceed $\|\sum_iy_i\otimes z_i\|_{\min}$, with $\otimes$ and $\|\cdot\|_{\min}$ as in \Cref{sec:introduction}.

\begin{lemma}[cf.~{\cite[Lemmas~4.3--4.5]{OpenAI2026b}}]
\label[lemma]{lem:norm-comparison}
Let $0<t\le1/2$ and let $m$ be an integer with $m>4/t^2$. The elements $y_i=\lambda(s_i)\otimes\pi_t(s_i)$ of $P_t$ and $z_i=\rho(s_i)\otimes1$ of $C^*(\rho(G)\otimes1)$, $1\le i\le m$, satisfy
\[
\Bigl\|\sum_{i=1}^my_iz_i\Bigr\|\ge mt>2\sqrt m\ge\Bigl\|\sum_{i=1}^my_i\otimes z_i\Bigr\|_{\min}.
\]
\end{lemma}

\begin{proof}
For the lower bound we use the vector state given by $\delta_e\otimes\delta_e$. Since $y_iz_i=\lambda(s_i)\rho(s_i)\otimes\pi_t(s_i)$ and $\lambda(s_i)\rho(s_i)\delta_e=\delta_e$, \Cref{lem:deformation}(1) gives
\[
\Bigl\langle\sum_iy_iz_i(\delta_e\otimes\delta_e),\delta_e\otimes\delta_e\Bigr\rangle=\sum_i\langle\pi_t(s_i)\delta_e,\delta_e\rangle=mt,
\]
so $\|\sum_iy_iz_i\|\ge mt>2\sqrt m$ by the choice of $m$.

For the upper bound we may identify $P_t$ and $C^*(\rho(G)\otimes1)$ separately with $C^*_r(G)$, since isomorphisms of C$^*$-algebras induce isomorphisms of their minimal tensor products. The isomorphism $y\mapsto\sigma(W_t^*yW_t)$ of $P_t$ onto $C^*_r(G)$ sends $y_i$ to $\sigma(\lambda(s_i)\otimes\lambda(s_i))=\lambda(s_i)$. Conjugation by the unitary $U$ with $U\delta_h=\delta_{h^{-1}}$ maps $\rho(g)$ to $\lambda(g)$, and $x\otimes1\mapsto UxU^*$ is therefore an isomorphism of $C^*(\rho(G)\otimes1)$ onto $C^*_r(G)$ that sends $z_i$ to $\lambda(s_i)$. Hence
\[
\Bigl\|\sum_iy_i\otimes z_i\Bigr\|_{\min}=\Bigl\|\sum_i\lambda(s_i)\otimes\lambda(s_i)\Bigr\|=\Bigl\|\sum_i\lambda(s_i)\Bigr\|,
\]
the last equality because $V(\lambda(s_i)\otimes\lambda(s_i))V^*=1\otimes\lambda(s_i)$.

Haagerup's inequality for words of length one \cite[Lemma~1.4]{Haagerup1979} gives $\|\sum_i\lambda(s_i)\|\le2\sqrt m$. To see this directly, we split $\sum_i\lambda(s_i)$ into a length-increasing and a length-decreasing part, which map $\delta_h$ to the sums of the $\delta_{s_ih}$ with $|s_ih|=|h|+1$ and with $|s_ih|=|h|-1$, respectively. In the length-increasing part, deleting the first letter of $s_ih$ recovers $h$, so the images of distinct basis vectors have disjoint supports. As each image is a sum of at most $m$ distinct basis vectors, this part has norm at most $\sqrt m$. The length-decreasing part has a nonzero $(g,h)$-entry exactly when $g=s_ih$ for some $i$ with $|g|=|h|-1$, that is, when $h=s_i^{-1}g$ with $|h|=|g|+1$. It is therefore the adjoint of the length-increasing part of $\sum_i\lambda(s_i^{-1})$, and the same argument bounds its norm by $\sqrt m$. Adding the two bounds, we obtain
\[
\Bigl\|\sum_{i=1}^m\lambda(s_i)\Bigr\|\le2\sqrt m.\qedhere
\]
\end{proof}

Conjugation by $V$ shows that for $P_0$ the two norms compared in \Cref{lem:norm-comparison} agree. This conjugation maps $P_0$ onto $1\otimes C^*_r(G)$, and it is the identity on $C^*(\rho(G)\otimes1)$, since on each subspace $\ell^2(G)\otimes\delta_h$ the unitary $V$ acts on the first factor by $\lambda(h)^*$, which commutes with $\rho(G)$. After this conjugation the elements of $P_0$ act on the second tensor factor and those of $C^*(\rho(G)\otimes1)$ on the first, so the spatial definition of the minimal tensor norm gives
\[
\Bigl\|\sum_iy_iz_i\Bigr\|=\Bigl\|\sum_iy_i\otimes z_i\Bigr\|_{\min}\qquad\bigl(y_i\in P_0,\ z_i\in C^*(\rho(G)\otimes1)\bigr).
\]

%% file: sections/algebras.tex
\section{Extensions by a common ideal}
\label{sec:algebras}

The algebras $P_t$ are isomorphic to one another, yet for $t>0$ every isomorphism $P_0\to P_t$ changes the norm of some sum $\sum_iy_iz_i$ with the $z_i\in C^*(\rho(G)\otimes1)$ held fixed. To distinguish algebras up to isomorphism by these norms, we add a common ideal to the amplifications $P_t\otimes1$ and obtain algebras $F_t$. This ideal is the only nonzero proper ideal of each $F_t$, so an isomorphism $F_0\to F_t$ would map it onto itself. Compressing $P_0\otimes1$ into matrix algebras inside the ideal and using their nuclearity, we show that such an isomorphism would give $\|\sum_iy_iz_i\|\le\|\sum_iy_i\otimes z_i\|_{\min}$ for all finite families $y_i\in P_t$ and $z_i\in C^*(\rho(G)\otimes1)$, which \Cref{lem:norm-comparison} excludes for $0<t\le1/2$. Thus $F_t\not\cong F_0$ (\Cref{prop:not-isomorphic}), although there is a unital linear bijection $F_0\to F_t$ within $8t$ of the inclusion at every matrix level (\Cref{prop:close}).

Let $H_0$ be a separable infinite-dimensional Hilbert space and $L=\ell^2(G)\otimes H_0$. On $\ell^2(G)\otimes L=\ell^2(G)\otimes\ell^2(G)\otimes H_0$ let
\[
I=C^*_r(G)\otimes\mathcal K(L),\qquad F_t=I+P_t\otimes1_{H_0}\quad(0\le t\le1/2).
\]
The generators $\lambda(g)\otimes\pi_t(g)\otimes1_{H_0}$ of $P_t\otimes1_{H_0}$ lie in $C^*_r(G)\otimes B(L)$, in which $I$ is an ideal because $\mathcal K(L)$ is an ideal of $B(L)$. Thus $F_t$, the sum of a C$^*$-subalgebra and an ideal of $C^*_r(G)\otimes B(L)$, is a separable unital C$^*$-algebra.

Without the factor $H_0$, the ideal would be $C^*_r(G)\otimes\mathcal K(\ell^2(G))$. By \Cref{lem:deformation}(2), the generators $\lambda(g)\otimes\pi_t(g)$ and $\lambda(g)\otimes\lambda(g)$ agree modulo this ideal for every $g\in G$, so the algebras $C^*_r(G)\otimes\mathcal K(\ell^2(G))+P_t$ would coincide for all $t$. With $H_0$, the ideal $I$ lies in $B(\ell^2(G)\otimes\ell^2(G))\otimes\mathcal K(H_0)$, and the following lemma gives a homomorphism that vanishes there and maps each $y\otimes1_{H_0}$ to $y$. In particular, the amplification of a nonzero difference $\lambda(g)\otimes\pi_t(g)-\lambda(g)\otimes\lambda(g)$ does not lie in $I$.

\begin{lemma}
\label[lemma]{lem:scalar-quotient}
Let $K$ be a Hilbert space, and let $\chi$ be the character of $\mathbb C1+\mathcal K(H_0)$ that vanishes on $\mathcal K(H_0)$. Then $\mathrm{id}\otimes\chi$ is a $*$-homomorphism of $B(K)\otimes(\mathbb C1+\mathcal K(H_0))$ onto $B(K)$ that maps $y\otimes1_{H_0}+c$ to $y$ for $y\in B(K)$ and $c\in B(K)\otimes\mathcal K(H_0)$. In particular, $\|y\|\le\|y\otimes1_{H_0}+c\|$.
\end{lemma}

\begin{proof}
Since $H_0$ is infinite-dimensional, $1\notin\mathcal K(H_0)$. The quotient of $\mathbb C1+\mathcal K(H_0)$ by $\mathcal K(H_0)$ is therefore $\mathbb C$, and the quotient map is $\chi(\mu1+a)=\mu$, $a\in\mathcal K(H_0)$. The algebraic tensor product of the identity of $B(K)$ and $\chi$ extends to a $*$-homomorphism $\mathrm{id}\otimes\chi$ of the minimal tensor products \cite[Theorem~3.5.3]{BrownOzawa2008}. This homomorphism maps $y\otimes1_{H_0}$ to $y$ and vanishes on $B(K)\otimes\mathcal K(H_0)$, since $\chi$ vanishes on $\mathcal K(H_0)$.
\end{proof}

\begin{proposition}
\label[proposition]{prop:structure}
Let $0\le t\le1/2$.
\begin{enumerate}
\item Every $x\in F_t$ has a unique decomposition $x=c+y\otimes1_{H_0}$ with $c\in I$ and $y\in P_t$, and $x\mapsto y$ is a $*$-homomorphism of $F_t$ onto $P_t$ with kernel $I$. In particular, $F_t/I\cong C^*_r(G)$, and $\|[y_{ij}]\|\le\|[c_{ij}+y_{ij}\otimes1_{H_0}]\|$ for all $n$ and all $c_{ij}\in I$, $y_{ij}\in P_t$, $1\le i,j\le n$.
\item The only ideals of $F_t$ are $0$, $I$ and $F_t$.
\item The center of $F_t$ is trivial.
\end{enumerate}
\end{proposition}

\begin{proof}
The homomorphism $\mathrm{id}\otimes\chi$ of \Cref{lem:scalar-quotient}, for the Hilbert space $\ell^2(G)\otimes\ell^2(G)$, gives (1). Its domain contains $F_t$, because $I\subset B(\ell^2(G)\otimes\ell^2(G))\otimes\mathcal K(H_0)$, and its restriction to $F_t$ maps $c+y\otimes1_{H_0}$ to $y$ for $c\in I$ and $y\in P_t$. This determines $y$, and hence $c$, uniquely, and the restriction is a $*$-homomorphism of $F_t$ onto $P_t$ with kernel $I$, so that $F_t/I\cong P_t\cong C^*_r(G)$. The inequality for matrices holds because $*$-homomorphisms are completely contractive.

To prove (2), let $J$ be a nonzero ideal of $F_t$ and $x\in J$ nonzero. The identity of $L$ is the strong limit of finite-rank projections $f$ on $L$, and $1\otimes f\in I$, so $x(1\otimes f)$ is a nonzero element of $J\cap I$ for some such $f$. The ideal $I=C^*_r(G)\otimes\mathcal K(L)$ is simple because $C^*_r(G)$ is, so $J$ contains $I$. Since $F_t/I$ is simple, $J/I$ is $0$ or $F_t/I$, and therefore $J=I$ or $J=F_t$.

Finally, (3) follows from (2). Irreducible representations of a C$^*$-algebra separate its points, so some irreducible representation of $F_t$ is nonzero on $I$. Its kernel does not contain $I$ and is therefore $0$ by (2). In a faithful irreducible representation central elements act as scalars, so the center of $F_t$ is trivial.
\end{proof}

We choose rank-$n$ projections $f_n$ on $L$, increasing strongly to $1$, so that compression by $1\otimes f_n$ maps $P_0\otimes1_{H_0}$ into a copy of $M_n$ in $I$. Fix an orthonormal basis $(\xi_k)$ of $H_0$, enumerate the orthonormal basis of $L$ formed by the vectors $\delta_h\otimes\xi_k$ as $\eta_j=\delta_{h_j}\otimes\xi_{k_j}$, $j\ge1$, and let $f_n$ be the projection of $L$ onto the span of $\eta_1,\dots,\eta_n$. Because $V$ acts on $\ell^2(G)\otimes\delta_h$ as $\lambda(h)^*\otimes1$, the unitary $V\otimes1_{H_0}$ acts on $\ell^2(G)\otimes\eta_j$ as $\lambda(h_j)^*\otimes1$ and therefore commutes with $1\otimes f_n$. With $|\eta_j\rangle\langle\eta_j|$ the projection onto $\mathbb C\eta_j$, the operator
\[
v_n=(V\otimes1_{H_0})(1\otimes f_n)=\sum_{j=1}^n\lambda(h_j)^*\otimes|\eta_j\rangle\langle\eta_j|
\]
lies in $I$ and satisfies $v_n^*v_n=v_nv_n^*=1\otimes f_n$. Hence $\gamma_n(a)=v_n^*(1\otimes a)v_n$ defines an isomorphism $\gamma_n$ of $f_nB(L)f_n\cong M_n$ onto a subalgebra of $I$. Since $VyV^*=1\otimes\sigma(y)$ for $y\in P_0$ and $V\otimes1_{H_0}$ commutes with $1\otimes f_n$,
\begin{equation}
\label{eq:compression}
(1\otimes f_n)(y\otimes1_{H_0})(1\otimes f_n)=\gamma_n\bigl(f_n(\sigma(y)\otimes1_{H_0})f_n\bigr)\qquad(y\in P_0).
\end{equation}

\begin{proposition}
\label[proposition]{prop:not-isomorphic}
For $0<t\le1/2$, the algebra $F_t$ is not isomorphic to $F_0$.
\end{proposition}

\begin{proof}
Suppose that $\Theta\colon F_0\to F_t$ is an isomorphism. We show, by compressing with the projections $\Theta(1\otimes f_n)$, that sums of products of the elements $\Theta(y\otimes1_{H_0})$, $y\in P_0$, with elements of $C^*(\rho(G))\otimes1_L$ still have norm at most that of the corresponding sums in the minimal tensor product, and then apply the homomorphism of \Cref{lem:scalar-quotient} to these sums to contradict \Cref{lem:norm-comparison}.

By \Cref{prop:structure}(2), $I$ is the only nonzero proper ideal of $F_0$ and of $F_t$, so $\Theta(I)=I$. Let $\mathcal D=C^*(\rho(G))\otimes1_L$, acting on $\ell^2(G)\otimes L$. Both $F_0$ and $F_t$ lie in $C^*_r(G)\otimes B(L)$, which commutes with $\mathcal D$ because $\lambda(G)$ commutes with $\rho(G)$. We first show that, for finite families $y_i\in P_0$ and $z_i\in\mathcal D$,
\begin{equation}
\label{eq:min-bound}
\Bigl\|\sum_i\Theta(y_i\otimes1_{H_0})z_i\Bigr\|\le\Bigl\|\sum_iy_i\otimes z_i\Bigr\|_{\min}.
\end{equation}

Put $b=\sum_i\Theta(y_i\otimes1_{H_0})z_i$ and $q_n=\Theta(1\otimes f_n)$. As $q_n$ commutes with every $z_i$, \Cref{eq:compression} gives
\[
q_nbq_n=\sum_i(\Theta\circ\gamma_n)\bigl(f_n(\sigma(y_i)\otimes1_{H_0})f_n\bigr)z_i.
\]
The representation $\Theta\circ\gamma_n$ of $f_nB(L)f_n$ and the inclusion of $\mathcal D$ have commuting ranges, so they give a representation of $f_nB(L)f_n\otimes_{\max}\mathcal D$. Since $f_nB(L)f_n\cong M_n$ is nuclear, this representation is contractive for the minimal tensor norm. Hence
\begin{align*}
\|q_nbq_n\|
&\le\Bigl\|\sum_if_n(\sigma(y_i)\otimes1_{H_0})f_n\otimes z_i\Bigr\|_{\min}\\
&\le\Bigl\|\sum_i(\sigma(y_i)\otimes1_{H_0})\otimes z_i\Bigr\|_{\min}=\Bigl\|\sum_iy_i\otimes z_i\Bigr\|_{\min},
\end{align*}
where the second inequality holds because compression by $f_n\otimes1$ does not increase the minimal tensor norm, and the equality because $y\mapsto\sigma(y)\otimes1_{H_0}$ is an isomorphism of $P_0$ onto a C$^*$-subalgebra of $B(L)$. Because $\Theta(I)=I$, the images $q_n$ of the approximate unit $(1\otimes f_n)$ of $I$ form an approximate unit of $I$. The action of $I$ on $\ell^2(G)\otimes L$ is nondegenerate, so $q_n\to1$ strongly. As $q_nbq_n\to b$ strongly, the bound on $\|q_nbq_n\|$ holds for $b$, which proves \Cref{eq:min-bound}.

Under the identifications $F_0/I\cong P_0$ and $F_t/I\cong P_t$ of \Cref{prop:structure}(1), $\Theta$ induces an isomorphism $\theta\colon P_0\to P_t$ with $\Theta(y\otimes1_{H_0})-\theta(y)\otimes1_{H_0}\in I$ for $y\in P_0$. Now let $y_i\in P_0$ and $z_i\in C^*(\rho(G)\otimes1)$ be finite families. The elements $z_i\otimes1_{H_0}$ lie in $\mathcal D$, and the homomorphism of \Cref{lem:scalar-quotient} for the Hilbert space $\ell^2(G)\otimes\ell^2(G)$ maps $\Theta(y_i\otimes1_{H_0})$ to $\theta(y_i)$ and $z_i\otimes1_{H_0}$ to $z_i$. Applying this contractive homomorphism to the sum on the left of \Cref{eq:min-bound}, formed with the $z_i\otimes1_{H_0}$, gives
\[
\Bigl\|\sum_i\theta(y_i)z_i\Bigr\|\le\Bigl\|\sum_iy_i\otimes(z_i\otimes1_{H_0})\Bigr\|_{\min}=\Bigl\|\sum_i\theta(y_i)\otimes z_i\Bigr\|_{\min},
\]
the equality because $\theta$ is an isomorphism of $P_0$ onto $P_t$ and $z\mapsto z\otimes1_{H_0}$ is an isomorphism of $C^*(\rho(G)\otimes1)$ onto $\mathcal D$. As $\theta$ maps $P_0$ onto $P_t$, this inequality holds for all finite families in $P_t$ and $C^*(\rho(G)\otimes1)$, contrary to \Cref{lem:norm-comparison}.
\end{proof}

Although $F_t$ is not isomorphic to $F_0$ for $t>0$, there is a linear map $T_t\colon F_0\to F_t$ close to the inclusion of $F_0$ in $B(\ell^2(G)\otimes L)$, defined for $c\in I$ and $y\in P_0$ by
\[
T_t(c+y\otimes1_{H_0})=c+W_tyW_t^*\otimes1_{H_0}.
\]
The map $T_t$ is well defined because the decomposition in \Cref{prop:structure}(1) is unique, and it maps $F_0$ onto $F_t$ because $W_tP_0W_t^*=P_t$.

\begin{proposition}
\label[proposition]{prop:close}
For $0\le t\le1/2$, $T_t\colon F_0\to F_t$ is a unital linear bijection with $\|T_t-\iota\|_{\mathrm{cb}}\le8t$ and $\|T_t^{-1}-\iota\|_{\mathrm{cb}}\le8t$, where $\iota$ denotes the inclusions of $F_0$ and $F_t$ into $B(\ell^2(G)\otimes L)$.
\end{proposition}

\begin{proof}
The map $c+y\otimes1_{H_0}\mapsto c+W_t^*yW_t\otimes1_{H_0}$, $c\in I$, $y\in P_t$, is inverse to $T_t$, and $T_t(1)=1$. Let $x=[c_{ij}+y_{ij}\otimes1_{H_0}]$ be an $n\times n$ matrix over $F_0$ and $y=[y_{ij}]$. Applying $T_t-\iota$ entrywise to $x$ gives $\bigl((1_n\otimes W_t)y(1_n\otimes W_t)^*-y\bigr)\otimes1_{H_0}$, whose norm is at most $2\|W_t-1\|\|y\|\le8t\|x\|$ by \Cref{lem:deformation} and \Cref{prop:structure}(1). The same argument with $W_t^*$ in place of $W_t$ applies to $T_t^{-1}$.
\end{proof}

\begin{remark}
\label[remark]{rem:approximation}
The quotient $P_t\cong C^*_r(G)$ of $F_t$ is not nuclear because $G$ is not amenable \cite[Theorem~4.2]{Lance1973}, and nuclearity passes to quotients \cite[Corollary~9.4.4]{BrownOzawa2008}, so the algebras $F_t$ are not nuclear. They do have the completely bounded approximation property with constant one, that is, the identity map of $F_t$ is a limit in the point-norm topology of finite-rank complete contractions. For $C^*_r(G)$ this is a theorem of de Cannière and Haagerup \cite[Corollary~3.11]{DeCanniereHaagerup1985}. Tensoring such maps with the compressions of $\mathcal K(L)$ by $f_n$ gives the property for $I=C^*_r(G)\otimes\mathcal K(L)$. Since the $*$-homomorphism $y\mapsto y\otimes1_{H_0}$ splits the quotient map $F_t\to P_t$ of \Cref{prop:structure}(1), the property holds for $F_t$ by a theorem of Dykema and Smith \cite[Theorem~1]{DykemaSmith2005}.

Christensen, Sinclair, Smith, White and Winter proved that a C$^*$-algebra sufficiently close in Kadison--Kastler distance to a separable nuclear C$^*$-algebra is isomorphic to it \cite[Theorem~A]{Christensen2012}. The algebras $F_t$ show that nuclearity cannot be replaced here by the completely bounded approximation property with constant one. Indeed, let $0<t\le1/2$ and let $x$ be a contraction in $M_n(F_0)$. By \Cref{prop:close}, the matrix obtained by applying $T_t$ entrywise to $x$ lies within $8t$ of $x$ and has norm at most $1+8t$, so dividing it by $1+8t$ gives a contraction in $M_n(F_t)$ within $16t$ of $x$. The same holds for $T_t^{-1}$. As these estimates hold for every $n$, $d_{\mathrm{KK}}(F_0,F_t)\le d^{\mathrm{cb}}_{\mathrm{KK}}(F_0,F_t)\le16t$, while $F_t\not\cong F_0$ by \Cref{prop:not-isomorphic}.

Ricard and Roydor proved a theorem of the same kind for the completely bounded Banach--Mazur distance between C$^*$-algebras $A$ and $B$, the infimum of $\|\Phi\|_{\mathrm{cb}}\|\Phi^{-1}\|_{\mathrm{cb}}$ over linear bijections $\Phi\colon A\to B$ with $\Phi$ and $\Phi^{-1}$ completely bounded. They showed that every separable nuclear C$^*$-algebra $A$ has an $\varepsilon_0>0$ such that every C$^*$-algebra at distance less than $1+\varepsilon_0$ from $A$ is isomorphic to $A$ \cite[Theorem~A]{Ricard2014}. \Cref{prop:close} gives $\|T_t\|_{\mathrm{cb}}\|T_t^{-1}\|_{\mathrm{cb}}\le(1+8t)^2$, which tends to $1$ as $t$ tends to $0$. Since $F_t\not\cong F_0$, the algebra $F_0$ has no such $\varepsilon_0$, and nuclearity cannot be replaced by the completely bounded approximation property with constant one in this theorem either.
\end{remark}

%% file: sections/prescribed-corner.tex
\section{Simple algebras with a prescribed corner}
\label{sec:corner}

The proof of \Cref{prop:not-isomorphic} begins with the ideal $I$, which every isomorphism $F_0\to F_t$ maps onto itself. A simple algebra has no nonzero proper ideal, and in place of $I$ we use a corner of a maximal tensor product. Fix a nonzero separable unital exact C$^*$-algebra $E$, and call a C$^*$-subalgebra of $E$ unital if it contains the unit of $E$. For every unital C$^*$-subalgebra $D$ of $E$ we construct a unital, separable, simple, exact C$^*$-algebra $S(D)$ such that $D$ is isomorphic to a corner of $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, where $C^*_r(\Gamma)^{\mathrm{op}}$ is the opposite algebra of the reduced group C$^*$-algebra of $\Gamma=\mathrm{SL}_3(\mathbb Z)$. If a linear bijection $D_1\to D_2$ between two such subalgebras and its inverse are both close in completely bounded norm to the inclusions into $E$, then $S(D_1)$ and $S(D_2)$ are close in completely bounded Kadison--Kastler distance (\Cref{prop:prescribed-corner}). The corners of $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ fall into only countably many isomorphism classes (\Cref{lem:countable}), so each isomorphism class of algebras $S(D)$ arises from at most countably many isomorphism classes of $D$. Continuum many pairwise nonisomorphic algebras $D$ therefore give continuum many pairwise nonisomorphic algebras among the $S(D)$. In \Cref{sec:invariant} we construct such algebras $D$ from $F_0$ and the $F_t$.

Since $\Gamma$ has property (T) by a theorem of Kazhdan \cite{Kazhdan1967} (see also \cite[Theorem~4.2.5]{BekkaDeLaHarpeValette2008}), its full group C$^*$-algebra $C^*(\Gamma)$ contains the Kazhdan projection. In the unital representation of $C^*(\Gamma)$ that corresponds to a unitary representation of $\Gamma$, this projection acts as the projection onto the invariant vectors \cite[Lemma~2]{AkemannWalter1981}. The unitaries $u_g$, $g\in\Gamma$, of the left regular representation on $\ell^2(\Gamma)$, $u_g\delta_h=\delta_{gh}$, generate the reduced group C$^*$-algebra $C^*_r(\Gamma)$. We write $b^{\mathrm{op}}$ for $b\in C^*_r(\Gamma)$ regarded as an element of the opposite algebra $C^*_r(\Gamma)^{\mathrm{op}}$, which has the same linear structure and involution and the reversed product. In particular $(u_g^*)^{\mathrm{op}}(u_h^*)^{\mathrm{op}}=(u_h^*u_g^*)^{\mathrm{op}}=(u_{gh}^*)^{\mathrm{op}}$, so $w_g=u_g\otimes(u_g^*)^{\mathrm{op}}$ defines a unitary representation $g\mapsto w_g$ of $\Gamma$ in $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$. Let $p$ be the image of the Kazhdan projection under the induced $*$-homomorphism $C^*(\Gamma)\to C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$. Then $p$ acts in every unital representation of $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ as the projection onto the vectors invariant under all $w_g$. For a nonzero unital C$^*$-algebra $C$, let $p_C$ be the image of $p$ under the $*$-homomorphism $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\to(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ induced by $a\mapsto1_C\otimes a$ on the first factor.

For an infinite discrete subgroup with property (T) of a connected simple Lie group of real rank one, Skandalis showed in the proof of \cite[Corollary~4.5]{Skandalis1988} that the analogous projection is a nonzero element of the kernel of the canonical map from the maximal onto the minimal tensor product. The following lemma shows that $p_C$ is such an element and identifies the corner that it cuts out.

\begin{lemma}
\label[lemma]{lem:kazhdan-corner}
Let $C$ be a nonzero unital C$^*$-algebra. Then $p_C$ is a nonzero projection in the kernel of the canonical map from $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ onto $(C\otimes C^*_r(\Gamma))\otimes C^*_r(\Gamma)^{\mathrm{op}}$, and the map
\[
C\longrightarrow p_C\bigl((C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\bigr)p_C,\qquad c\longmapsto(c\otimes1\otimes1)p_C,
\]
is an isomorphism.
\end{lemma}

\begin{proof}
The corner is computed from the identity
\begin{equation}
\label{eq:trace}
p(a\otimes b^{\mathrm{op}})p=\tau(ab)\,p\qquad(a,b\in C^*_r(\Gamma)),
\end{equation}
where $\tau(x)=\langle x\delta_e,\delta_e\rangle$ is the canonical trace of $C^*_r(\Gamma)$ and $e$ is the identity of $\Gamma$. To prove \Cref{eq:trace}, represent $C^*_r(\Gamma)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ faithfully and unitally, and let $\zeta$ be a unit vector in the range of $p$, that is, a unit vector invariant under all $w_g$. The state $\omega(a)=\langle(a\otimes1)\zeta,\zeta\rangle$ of $C^*_r(\Gamma)$ satisfies $\omega(u_gau_g^*)=\omega(a)$, since $w_g(a\otimes1)w_g^*=u_gau_g^*\otimes1$ and $w_g\zeta=\zeta$. Replacing $a$ by $au_g$ gives $\omega(u_ga)=\omega(au_g)$. As the $u_g$ span a dense subspace of $C^*_r(\Gamma)$, the state $\omega$ is tracial. The group $\Gamma$ has trivial center and, being a lattice in $\mathrm{SL}_3(\mathbb R)$, is Zariski dense in $\mathrm{SL}_3(\mathbb R)$ by the Borel density theorem, so $\tau$ is the unique tracial state of $C^*_r(\Gamma)$ by a theorem of Bekka, Cowling and de la Harpe \cite[Theorem~1]{BekkaCowlingDeLaHarpe1994}. Hence $\omega=\tau$ for every unit vector $\zeta$ in the range of $p$, and polarization gives $p(a\otimes1)p=\tau(a)p$. Finally, $(a\otimes u_g^{\mathrm{op}})w_g=au_g\otimes1$ and $w_gp=p$, so $p(a\otimes u_g^{\mathrm{op}})p=p(au_g\otimes1)p=\tau(au_g)p$, which gives \Cref{eq:trace} by linearity and continuity in $b$.

The projection $p_C$ lies in the C$^*$-algebra generated by $1\otimes C^*_r(\Gamma)\otimes1$ and $1\otimes1\otimes C^*_r(\Gamma)^{\mathrm{op}}$, which commutes with $C\otimes1\otimes1$. Hence $c\mapsto(c\otimes1\otimes1)p_C$ is a $*$-homomorphism into the corner cut out by $p_C$. Applying to \Cref{eq:trace} the homomorphism that defines $p_C$ and multiplying by $c\otimes1\otimes1$, we obtain
\[
p_C(c\otimes a\otimes b^{\mathrm{op}})p_C=\tau(ab)\,(c\otimes1\otimes1)p_C\qquad(c\in C,\ a,b\in C^*_r(\Gamma)).
\]
Since the elements $c\otimes a\otimes b^{\mathrm{op}}$ span a dense subspace of $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, the range of $c\mapsto(c\otimes1\otimes1)p_C$ is dense in the corner.

To see that $p_C$ lies in the kernel of the canonical map onto the minimal tensor product, represent $C$ faithfully and unitally on a Hilbert space $K$. On $K\otimes\ell^2(\Gamma)\otimes\ell^2(\Gamma)$, let $C$ act on $K$, and let $C^*_r(\Gamma)$ and $C^*_r(\Gamma)^{\mathrm{op}}$ act on the two copies of $\ell^2(\Gamma)$ by left translation and by right translation $u_g^{\mathrm{op}}\delta_h=\delta_{hg}$, respectively. The operator by which $b^{\mathrm{op}}$ acts is $b^*$ conjugated by the antiunitary operator that maps each $\delta_h$ to $\delta_{h^{-1}}$, so the representation of $C^*_r(\Gamma)^{\mathrm{op}}$ is faithful. Those of $C$ and $C^*_r(\Gamma)$ are faithful as well, and hence so is the resulting representation of $(C\otimes C^*_r(\Gamma))\otimes C^*_r(\Gamma)^{\mathrm{op}}$. In this representation, $1\otimes u_g\otimes(u_g^*)^{\mathrm{op}}$ acts as the identity of $K$ tensored with the unitary that maps $\delta_{h_1}\otimes\delta_{h_2}$ to $\delta_{gh_1}\otimes\delta_{h_2g^{-1}}$. Every orbit of this action of $\Gamma$ on $\Gamma\times\Gamma$ is infinite, so there are no nonzero invariant vectors. Since $p_C$ is the image of $p$, its image in the minimal tensor product acts as the projection onto the invariant vectors, that is, as $0$.

Now let $C^*_r(\Gamma)$ and $C^*_r(\Gamma)^{\mathrm{op}}$ act on the same copy of $\ell^2(\Gamma)$, by left and right translation, and $C$ on $K$ as before. The resulting representations of $C\otimes C^*_r(\Gamma)$ and $C^*_r(\Gamma)^{\mathrm{op}}$ on $K\otimes\ell^2(\Gamma)$ have commuting ranges, so they define a unital representation of $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, in which $1\otimes u_g\otimes(u_g^*)^{\mathrm{op}}$ acts as the identity of $K$ tensored with the unitary $\delta_h\mapsto\delta_{ghg^{-1}}$. The vectors $\zeta\otimes\delta_e$, $\zeta\in K$, are invariant under these unitaries, so $p_C$ acts as the identity on $K\otimes\mathbb C\delta_e$, where $(c\otimes1\otimes1)p_C$ acts as $c$. Hence $\|(c\otimes1\otimes1)p_C\|\ge\|c\|$, and the $*$-homomorphism $c\mapsto(c\otimes1\otimes1)p_C$ is isometric. Its range is therefore closed and, being dense, equals the corner cut out by $p_C$. Taking $c=1$ gives $p_C\ne0$.
\end{proof}

We apply \Cref{lem:kazhdan-corner} with $C=D\otimes(\mathcal O_2+\mathcal K)$, where $D$ is a unital C$^*$-subalgebra of $E$ and $\mathcal O_2$ and $\mathcal K$ are the Cuntz algebra and the algebra of compact operators on $\ell^2(\mathbb N)$. In the resulting copy of $C$, the projection corresponding to $1\otimes f$, for a rank-one projection $f\in\mathcal K$, cuts out a copy of $D$. The algebra $S(D)$ is an inductive limit of matrix algebras over $C\otimes C^*_r(\Gamma)$, whose connecting maps are direct sums of the identity and a second summand obtained by applying entrywise a unital embedding of $E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$ into its subalgebra $1\otimes\mathcal O_2\otimes1$, chosen once for all $D$. The second summand is injective and takes values in matrices over $1\otimes\mathcal O_2\otimes1$, a simple subalgebra that contains the unit, and this makes the limit simple. Since $\mathcal O_2$ is nuclear, the second summand, tensored with the identity of $C^*_r(\Gamma)^{\mathrm{op}}$, factors through the minimal tensor product and vanishes on $p_C$ by \Cref{lem:kazhdan-corner}. At every later stage the image of $p_C$ is therefore $\mathrm{diag}(p_C,0,\dots,0)$, which cuts out the original corner together with the copy of $D$ inside it.

On $\ell^2(\mathbb N)$, the isometries $\delta_j\mapsto\delta_{2j-1}$ and $\delta_j\mapsto\delta_{2j}$, $j\ge1$, generate a copy of the Cuntz algebra $\mathcal O_2$, which is simple and nuclear \cite[Theorem~1.12 and \S2.3]{Cuntz1977}. As $\mathcal O_2$ is simple and its unit does not belong to $\mathcal K=\mathcal K(\ell^2(\mathbb N))$, we have $\mathcal O_2\cap\mathcal K=0$. Thus the C$^*$-algebra $\mathcal O_2+\mathcal K$ is a split extension of $\mathcal O_2$ by $\mathcal K$, and it is exact because $\mathcal O_2$ and $\mathcal K$ are \cite[IV.3.4.20]{Blackadar2006}. Since $E$ is exact by assumption and $C^*_r(\Gamma)$ is exact \cite[Theorem~6]{GuentnerHigsonWeinberger2005}, the minimal tensor product $E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$ is exact \cite[Proposition~10.2.7]{BrownOzawa2008}. This algebra is also separable and unital, so the theorem of Kirchberg and Phillips \cite[Theorem~2.8]{KirchbergPhillips2000} gives a unital injective $*$-homomorphism
\[
\psi\colon E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)\longrightarrow1\otimes\mathcal O_2\otimes1.
\]
For every unital C$^*$-subalgebra $D$ of $E$, the algebra $1\otimes\mathcal O_2\otimes1$ is contained in $D\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$, because $D$ contains the unit of $E$.

Let $S(E)$ be the inductive limit of the algebras $M_{2^k}(E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma))$, $k\ge0$, with the connecting maps
\begin{equation}
\label{eq:connecting}
x\longmapsto\begin{pmatrix}x&0\\0&\psi^{(2^k)}(x)\end{pmatrix},
\end{equation}
where $\psi^{(2^k)}$ applies $\psi$ entrywise. For a unital C$^*$-subalgebra $D$ of $E$, the connecting maps restrict to unital injective maps between the algebras $M_{2^k}(D\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma))$. We call these algebras the stages of $S(D)$ and let $S(D)\subset S(E)$ be their inductive limit, the closure of the union of their images. All the algebras $S(D)$ share the unit of $S(E)$. Connecting maps with an identity block also occur in Dadarlat's construction of nonnuclear subalgebras of AF algebras, where one component of each connecting map pairs the identity with a finite-dimensional unital representation instead of an embedding into $\mathcal O_2$ \cite[Definition~3 and Remark~4]{Dadarlat2000}.

\begin{proposition}
\label[proposition]{prop:prescribed-corner}
Let $D$, $D_1$ and $D_2$ be unital C$^*$-subalgebras of $E$.
\begin{enumerate}
\item $S(D)$ is unital, separable, simple and exact.
\item $D$ is isomorphic to a corner $q\bigl(S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\bigr)q$ for some nonzero projection $q$ in $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$.
\item If $\Phi\colon D_1\to D_2$ is a linear bijection with $\|\Phi-\iota\|_{\mathrm{cb}}\le\varepsilon$ and $\|\Phi^{-1}-\iota\|_{\mathrm{cb}}\le\varepsilon$ for some $\varepsilon>0$, where $\iota$ denotes the inclusions of $D_1$ and $D_2$ into $E$, then $d^{\mathrm{cb}}_{\mathrm{KK}}(S(D_1),S(D_2))\le2\varepsilon$, the distance being computed in $S(E)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), note first that the stages of $S(E)$ are matrix algebras over the separable exact algebra $E\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$, hence separable and exact. As the connecting maps \Cref{eq:connecting} are injective, $S(E)$ is separable and exact \cite[IV.3.4.4]{Blackadar2006}, and so is its C$^*$-subalgebra $S(D)$ \cite[IV.3.4.3]{Blackadar2006}, which contains the unit of $S(E)$.

Let $J$ be a proper closed ideal of $S(D)$, and let $x$ be an element of $J$ that lies in the stage $M_m(D\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma))$, $m=2^k$. By \Cref{eq:connecting}, compressing the image of $x$ in the next stage by $\mathrm{diag}(0,1)$ gives $\mathrm{diag}(0,\psi^{(m)}(x))$, which lies in $J\cap M_{2m}(1\otimes\mathcal O_2\otimes1)$. The unit of this simple matrix algebra is the unit of $S(D)$, so its intersection with the proper ideal $J$ is a proper ideal of the matrix algebra and hence $0$. Since $\psi^{(m)}$ is injective, $x=0$. Thus the quotient map $S(D)\to S(D)/J$ is injective, and so isometric, on every stage. Being isometric on the dense union of the stages, it is isometric on $S(D)$, and its kernel $J$ is $0$, so $S(D)$ is simple.

For (2) we first apply \Cref{lem:kazhdan-corner} to the stage with $k=0$. Put $C=D\otimes(\mathcal O_2+\mathcal K)$, a nonzero unital C$^*$-algebra, so that this stage is $C\otimes C^*_r(\Gamma)$, and let $\kappa$ be the canonical map from $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ onto $(C\otimes C^*_r(\Gamma))\otimes C^*_r(\Gamma)^{\mathrm{op}}$. Let $|\delta_1\rangle\langle\delta_1|\in\mathcal K$ be the projection onto $\mathbb C\delta_1$. The isomorphism $c\mapsto(c\otimes1\otimes1)p_C$ of \Cref{lem:kazhdan-corner} maps the projection $1\otimes|\delta_1\rangle\langle\delta_1|$ of $C$ to the nonzero projection
\[
\tilde p=(1\otimes|\delta_1\rangle\langle\delta_1|\otimes1\otimes1)\,p_C.
\]
Since $\tilde p\le p_C$ and $\kappa(p_C)=0$, we have $\kappa(\tilde p)=0$. As $|\delta_1\rangle\langle\delta_1|(\mathcal O_2+\mathcal K)|\delta_1\rangle\langle\delta_1|=\mathbb C|\delta_1\rangle\langle\delta_1|$, the projection $1\otimes|\delta_1\rangle\langle\delta_1|$ cuts out $D\otimes|\delta_1\rangle\langle\delta_1|$ in $C$. The isomorphism of \Cref{lem:kazhdan-corner} maps this copy of $D$ onto the corner cut out by $\tilde p$.

The map $\psi$ sends $C\otimes C^*_r(\Gamma)$ into $1\otimes\mathcal O_2\otimes1$, whose maximal and minimal tensor products with $C^*_r(\Gamma)^{\mathrm{op}}$ coincide because $\mathcal O_2$ is nuclear. As maps into this tensor product, $\psi\otimes_{\max}\mathrm{id}=(\psi\otimes\mathrm{id})\circ\kappa$. Hence $\psi\otimes_{\max}\mathrm{id}$ vanishes on $\tilde p$ and on its corner. If we identify $M_{2^k}(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ with $M_{2^k}\bigl((C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\bigr)$, then by \Cref{eq:connecting} the $k$-th connecting map tensored with the identity of $C^*_r(\Gamma)^{\mathrm{op}}$ becomes
\[
y\longmapsto\mathrm{diag}\bigl(y,(\psi\otimes_{\max}\mathrm{id})^{(2^k)}(y)\bigr),
\]
where the entries of the second summand are mapped into $(C\otimes C^*_r(\Gamma))\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ by the homomorphism induced by the inclusion of $1\otimes\mathcal O_2\otimes1$ in $C\otimes C^*_r(\Gamma)$. The first summand is the identity and the second is contractive, so this map is isometric. The second summand vanishes on matrices whose entries lie in the corner of $\tilde p$. The image at the $k$-th stage of an element $c$ of this corner is thus the $2^k\times2^k$ matrix $\mathrm{diag}(c,0,\dots,0)$, and in particular the image of $\tilde p$ is $\mathrm{diag}(\tilde p,0,\dots,0)$.

To see that the maximal tensor products $B_k$ of the stages with $C^*_r(\Gamma)^{\mathrm{op}}$ embed isometrically in $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, let $\mathcal U$ be their inductive limit with the isometric maps induced by \Cref{eq:connecting}. The maps $x\mapsto x\otimes1$ on the stages of $S(D)$ are compatible with the connecting maps and induce a unital $*$-homomorphism of $S(D)$ into $\mathcal U$. The connecting maps of $S(D)$ are unital, so the copies of $1\otimes C^*_r(\Gamma)^{\mathrm{op}}$ at the different stages coincide in $\mathcal U$, and this copy commutes with the image of every stage, hence with the image of $S(D)$. The universal property of the maximal tensor product now gives a $*$-homomorphism $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\to\mathcal U$. The composite
\[
B_k\longrightarrow S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\longrightarrow\mathcal U,
\]
whose first map is induced by the inclusion of the $k$-th stage, agrees on elementary tensors, hence everywhere, with the isometric map of $B_k$ into $\mathcal U$, and the first map is therefore isometric.

In particular, the image $q$ of $\tilde p$ in $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ is a nonzero projection. Compressing a matrix $[x_{ij}]$ in $B_k$ by the image $\mathrm{diag}(\tilde p,0,\dots,0)$ of $\tilde p$ gives $\mathrm{diag}(\tilde px_{11}\tilde p,0,\dots,0)$, the image of the element $\tilde px_{11}\tilde p$ of $B_0$. Since the stages have dense union in $S(D)$, the images of the algebras $B_k$ have dense union in $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$. Compressing this union by $q$ gives the image of the corner of $\tilde p$, a copy of $D$, which is closed and therefore equals the corner $q\bigl(S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\bigr)q$.

We prove (3) one stage at a time, since the maps induced by $\Phi$ need not commute with the connecting maps. The bound $\|\Phi-\iota\|_{\mathrm{cb}}\le\varepsilon$ gives $\|\Phi\|_{\mathrm{cb}}\le1+\varepsilon$, so $\Phi/(1+\varepsilon)$ is a complete contraction, and
\[
\Bigl\|\frac{\Phi}{1+\varepsilon}-\iota\Bigr\|_{\mathrm{cb}}\le\frac{\|\Phi-\iota\|_{\mathrm{cb}}+\varepsilon\|\iota\|_{\mathrm{cb}}}{1+\varepsilon}\le2\varepsilon.
\]
Since tensoring with an identity map does not increase completely bounded norms on minimal tensor products, the map $\Phi/(1+\varepsilon)\otimes\mathrm{id}\otimes\mathrm{id}$ on $D_1\otimes(\mathcal O_2+\mathcal K)\otimes C^*_r(\Gamma)$ is again a complete contraction within $2\varepsilon$ of the inclusion in completely bounded norm, and so is the map that applies it entrywise to matrices. Fix $n$ and $k$. Every contraction $x$ in $M_n$ over the $k$-th stage of $S(D_1)$ is therefore within $2\varepsilon$ of its image, which is a contraction in $M_n$ over the $k$-th stage of $S(D_2)$. The inclusions of the stages into $S(E)$ are injective $*$-homomorphisms, so they preserve these matrix norms. Since the union of the stages is dense in $S(D_1)$, contractions in $M_n$ over the stages are dense in the unit ball of $M_n(S(D_1))$. The distance to the unit ball of $M_n(S(D_2))$ is a $1$-Lipschitz function, so every contraction in $M_n(S(D_1))$ lies within $2\varepsilon$ of that unit ball. The same argument with $\Phi^{-1}$ gives the estimate with $D_1$ and $D_2$ interchanged. As $n$ is arbitrary, $d^{\mathrm{cb}}_{\mathrm{KK}}(S(D_1),S(D_2))\le2\varepsilon$.
\end{proof}

%% file: sections/countable-invariant.tex
\section{A countable invariant}
\label{sec:invariant}

By \Cref{prop:prescribed-corner}(2), each unital C$^*$-subalgebra $D$ of $E$ is isomorphic to a corner of $S(D)\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$. An isomorphism of $S(D_1)$ onto $S(D_2)$, tensored with the identity of $C^*_r(\Gamma)^{\mathrm{op}}$, need not map the projection chosen for $D_1$ in \Cref{prop:prescribed-corner}(2) to the one chosen for $D_2$, and we therefore consider all corners. For a unital C$^*$-algebra $A$, let $\mathscr P(A)$ be the set of isomorphism classes of the corners $q\bigl(A\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}\bigr)q$, where $q$ ranges over the nonzero projections of $A\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$. Writing $[D]$ for the isomorphism class of $D$, we thus have $[D]\in\mathscr P(S(D))$.

\begin{lemma}
\label[lemma]{lem:countable}
Let $A$ be a separable unital C$^*$-algebra. Then $\mathscr P(A)$ is countable, and $\mathscr P(B)=\mathscr P(A)$ for every C$^*$-algebra $B$ isomorphic to $A$.
\end{lemma}

\begin{proof}
An isomorphism of $A$ onto $B$ induces an isomorphism of the maximal tensor products with $C^*_r(\Gamma)^{\mathrm{op}}$, which maps the nonzero projections of the first bijectively onto those of the second and the corner of each projection onto the corner of its image. Hence $\mathscr P(B)=\mathscr P(A)$. The algebra $A\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$ is separable because $A$ and $C^*_r(\Gamma)$ are, so its set of projections has a countable dense subset. In the unital algebra $A\otimes_{\max}C^*_r(\Gamma)^{\mathrm{op}}$, two projections $q_1$ and $q_2$ with $\|q_1-q_2\|<1$ are unitarily equivalent \cite[II.3.3.4]{Blackadar2006}, and conjugation by such a unitary maps the corner of $q_1$ onto the corner of $q_2$. The corner of every nonzero projection is therefore isomorphic to the corner of a projection in the countable dense subset, and $\mathscr P(A)$ is countable.
\end{proof}

We now construct the algebras $D$. \Cref{prop:not-isomorphic} distinguishes each $F_t$ with $0<t\le1/2$ from $F_0$, while \Cref{prop:close} shows that $F_t$ is close to $F_0$ when $t$ is small. From $F_0$ and the $F_t$ we build continuum many algebras $D_\alpha$, indexed by $\alpha\in\{0,1\}^{\mathbb N}$, whose elements are continuous functions on a compact space $X$ with connected components $X_1,X_2,\dots$ and one further point, with values in $F_0$ on $X_n$ if $\alpha_n=0$ and in $F_{t_n}$ if $\alpha_n=1$, where $t_n=2^{-n-3}$. Since the algebras $F_t$ have trivial center (\Cref{prop:structure}(3)), an isomorphism of $D_\alpha$ onto $D_\beta$ induces a homeomorphism of $X$, which maps connected components onto connected components. We choose the spaces $X_n$ pairwise nonhomeomorphic and with more than one point, so that this homeomorphism maps each $X_n$ onto itself. Comparing values at corresponding points of $X_n$ then gives $F_{\alpha_nt_n}\cong F_{\beta_nt_n}$, and \Cref{prop:not-isomorphic} forces $\alpha_n=\beta_n$. On the other hand, if $\alpha_n=0$ for $n\le N$, the fibers of $D_\alpha$ and of the algebra $D_{\mathbf 0}$ of the zero sequence agree on $X_1,\dots,X_N$, and on each $X_n$ with $\alpha_n=1$ the bijection $T_{t_n}\colon F_0\to F_{t_n}$ of \Cref{prop:close} and its inverse are within $8t_n=2^{-n}$ of the respective inclusions at every matrix level.

For $n\ge1$, let $X_n$ be the space obtained from $n+3$ copies of $[0,1]$ by identifying their endpoints $0$ to one point, the center of $X_n$. Removing the center from $X_n$ leaves $n+3$ connected components, and removing any other point leaves at most two, so no two of the spaces $X_n$ are homeomorphic. Let $X$ be the one-point compactification of the disjoint union of the $X_n$, with point at infinity $\infty$.

The construction of \Cref{sec:corner} needs one separable unital exact C$^*$-algebra that contains all the $D_\alpha$ as unital C$^*$-subalgebras. The algebras $F_t$ were defined as subalgebras of $B(\ell^2(G)\otimes L)$, which is not separable, so we let the elements of the $D_\alpha$ take values in the smaller C$^*$-algebra
\[
E_0=C^*_r(G)\otimes\bigl(C^*_r(G)+\mathcal K(\ell^2(G))\bigr)\otimes\bigl(\mathbb C1+\mathcal K(H_0)\bigr)
\]
on $\ell^2(G)\otimes\ell^2(G)\otimes H_0=\ell^2(G)\otimes L$. Every $F_t=I+P_t\otimes1_{H_0}$, $0\le t\le1/2$, lies in $E_0$. Indeed, $E_0$ contains $I=C^*_r(G)\otimes\mathcal K(\ell^2(G))\otimes\mathcal K(H_0)$. Since $\pi_0=\lambda$ and $\pi_t(g)-\lambda(g)$ has finite rank for $0<t\le1/2$ by \Cref{lem:deformation}(2), each $\pi_t(g)$ lies in the second factor of $E_0$, so $E_0$ also contains the generators $\lambda(g)\otimes\pi_t(g)\otimes1_{H_0}$ of $P_t\otimes1_{H_0}$.

In the C$^*$-algebra $C(X,E_0)$ of continuous functions from $X$ to $E_0$ with the supremum norm, let
\[
E=\{x\in C(X,E_0):x(\infty)\in\mathbb C1\}.
\]
For $\alpha\in\{0,1\}^{\mathbb N}$, let
\[
D_\alpha=\{x\in E:x(z)\in F_{\alpha_nt_n}\text{ for }z\in X_n,\ n\ge1\}.
\]
We write $\mathbf 0$ for the zero sequence, so that $D_{\mathbf 0}$ consists of the functions in $E$ with values in $F_0$. Continuity at $\infty$ is the only condition relating the values of an element of $D_\alpha$ on different $X_n$. A function $x$ on $X$ that is continuous on each $X_n$ and has the value $\mu1$ at $\infty$ is continuous at $\infty$ exactly when $\sup_{z\in X_n}\|x(z)-\mu1\|\to0$ as $n\to\infty$. Restriction to the $X_n$ therefore identifies $D_\alpha$ with the unitization of the $c_0$-direct sum of the algebras $C(X_n,F_{\alpha_nt_n})$. Because every $F_t$ contains the unit of $E_0$, the constant function $1$ lies in every $D_\alpha$, and each $D_\alpha$ is a unital C$^*$-subalgebra of $E$.

It remains to see that $E$ is separable and exact. Since $C^*_r(G)$ is simple and the identity operators on $\ell^2(G)$ and $H_0$ are not compact, the intersections $C^*_r(G)\cap\mathcal K(\ell^2(G))$ and $\mathbb C1\cap\mathcal K(H_0)$ are $0$, and the second and third factors of $E_0$ are split extensions of $C^*_r(G)$ and of $\mathbb C$ by algebras of compact operators. As $C^*_r(G)$ is exact \cite[Proposition~5.1.8]{BrownOzawa2008}, both factors are exact \cite[IV.3.4.20]{Blackadar2006}. The algebra $C(X)$ is separable because $X$ is compact and metrizable, and exact because it is commutative. Thus $C(X,E_0)\cong C(X)\otimes E_0$ is a minimal tensor product of four separable exact algebras and is separable and exact \cite[Proposition~10.2.7]{BrownOzawa2008}. Its C$^*$-subalgebra $E$ is therefore separable and exact as well \cite[IV.3.4.3]{Blackadar2006}.

\begin{lemma}
\label[lemma]{lem:encoding}
Let $\alpha,\beta\in\{0,1\}^{\mathbb N}$.
\begin{enumerate}
\item If $D_\alpha$ is isomorphic to $D_\beta$, then $\alpha=\beta$.
\item If $N\ge0$ is an integer and $\alpha_n=0$ for all $n\le N$, then there is a linear bijection $\Phi\colon D_{\mathbf 0}\to D_\alpha$ with $\|\Phi-\iota\|_{\mathrm{cb}}\le2^{-N-1}$ and $\|\Phi^{-1}-\iota\|_{\mathrm{cb}}\le2^{-N-1}$, where $\iota$ denotes the inclusions of $D_{\mathbf 0}$ and $D_\alpha$ into $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), let $\Theta\colon D_\alpha\to D_\beta$ be an isomorphism. We first determine the center of $D_\alpha$. Evaluation at a point $z\in X_n$ maps $D_\alpha$ onto $F_{\alpha_nt_n}$, because $X_n$ is open and closed in $X$, so that the function equal to a given element of $F_{\alpha_nt_n}$ on $X_n$ and to $0$ elsewhere lies in $D_\alpha$. Every central element of $D_\alpha$ therefore takes values in the center of $F_{\alpha_nt_n}$ on $X_n$, and these values are scalars by \Cref{prop:structure}(3). At $\infty$ every element of $D_\alpha$ has a scalar value by the definition of $E$. Hence the center of $D_\alpha$ is $C(X)1=\{f1:f\in C(X)\}$, and likewise for $D_\beta$. As $\Theta$ maps the center of $D_\alpha$ onto that of $D_\beta$, there is a homeomorphism $h$ of $X$ with $\Theta(f1)=(f\circ h^{-1})1$ for $f\in C(X)$. Each $X_n$ is connected and open and closed in $X$, so the connected components of $X$ are the spaces $X_n$ and the point $\infty$, and $h$ maps each component onto a homeomorphic one. No two of the $X_n$ are homeomorphic and none of them is a point, so $h(X_n)=X_n$ for every $n$.

To compare the fibers at $z$ and $h(z)$, let $x\in D_\alpha$. The scalar function $\|x(\cdot)\|^2$ is continuous, and $0\le x^*x\le\|x(\cdot)\|^2\,1$ because these inequalities hold at every point of $X$. Applying $\Theta$, which maps $\|x(\cdot)\|^2\,1$ to the central element whose value at $h(z)$ is $\|x(z)\|^2\,1$, and evaluating at $h(z)$ gives
\[
0\le\Theta(x)(h(z))^*\,\Theta(x)(h(z))\le\|x(z)\|^2\,1\qquad(z\in X).
\]
Thus $x(z)=0$ implies $\Theta(x)(h(z))=0$, and $\Theta^{-1}$, which induces the homeomorphism $h^{-1}$, gives the converse. For $z\in X_n$, the isomorphism $\Theta$ therefore maps the kernel of evaluation at $z$ on $D_\alpha$ onto the kernel of evaluation at $h(z)$ on $D_\beta$. Both evaluations are surjective and $h(z)\in X_n$, so passing to the quotients gives an isomorphism of $F_{\alpha_nt_n}$ onto $F_{\beta_nt_n}$. As $0<t_n\le1/2$, the algebra $F_{t_n}$ is not isomorphic to $F_0$ by \Cref{prop:not-isomorphic}. Hence $\alpha_n=\beta_n$.

For (2), let $(\Phi x)(z)=T_{\alpha_nt_n}(x(z))$ for $x\in D_{\mathbf 0}$ and $z\in X_n$, and $(\Phi x)(\infty)=x(\infty)$. On each $X_n$ the function $\Phi x$ is continuous with values in $F_{\alpha_nt_n}$, since $T_{\alpha_nt_n}$ is a bounded linear map of $F_0$ onto $F_{\alpha_nt_n}$. The norm of a matrix over $E$ is the supremum of the norms of its values, which are matrices over $E_0\subset B(\ell^2(G)\otimes L)$. For a matrix $x=[x_{ij}]$ over $D_{\mathbf 0}$ and $z\in X_n$, \Cref{prop:close} gives
\[
\bigl\|\bigl[(\Phi x_{ij})(z)-x_{ij}(z)\bigr]\bigr\|\le8\alpha_nt_n\bigl\|[x_{ij}(z)]\bigr\|\le\alpha_n2^{-n}\|x\|.
\]
In particular, for $x\in D_{\mathbf 0}$ the difference $\Phi x-x$ tends to $0$ uniformly on $X_n$ as $n\to\infty$, so $\Phi x$ is continuous at $\infty$ and lies in $D_\alpha$. By \Cref{prop:close}, applying $T_{\alpha_nt_n}^{-1}$ entrywise changes a matrix $b$ over $F_{\alpha_nt_n}$ by at most $8\alpha_nt_n\|b\|$. Using the maps $T_{\alpha_nt_n}^{-1}$ on the $X_n$ and keeping the value at $\infty$ therefore gives the inverse $\Phi^{-1}\colon D_\alpha\to D_{\mathbf 0}$. As $\alpha_n=0$ for $n\le N$, the factor $\alpha_n2^{-n}$ is at most $2^{-N-1}$ for every $n$, and both $\Phi$ and $\Phi^{-1}$ preserve the value at $\infty$. Taking the supremum over $X$ gives $\|\Phi-\iota\|_{\mathrm{cb}}\le2^{-N-1}$ and $\|\Phi^{-1}-\iota\|_{\mathrm{cb}}\le2^{-N-1}$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
We apply the construction of \Cref{sec:corner} to the algebra $E$ above and its unital C$^*$-subalgebras $D_\alpha$. The algebra $S(E)$ is separable by \Cref{prop:prescribed-corner}(1) with $D=E$, so we may represent $S(E)$ faithfully and unitally on a separable Hilbert space $H$. Put $\mathcal A=S(D_{\mathbf 0})$. By \Cref{prop:prescribed-corner}(1), every $S(D_\alpha)$ is unital, separable, simple and exact, and by the construction of \Cref{sec:corner} all these algebras share the unit of $S(E)$, which is $1_{\mathcal A}$.

For a fixed $\alpha$, every $\beta$ with $S(D_\beta)\cong S(D_\alpha)$ satisfies $[D_\beta]\in\mathscr P(S(D_\beta))=\mathscr P(S(D_\alpha))$ by \Cref{prop:prescribed-corner}(2) and \Cref{lem:countable}. As $\mathscr P(S(D_\alpha))$ is countable and $\beta\mapsto[D_\beta]$ is injective by \Cref{lem:encoding}(1), there are at most countably many such $\beta$.

Given $\varepsilon>0$, choose an integer $N\ge0$ with $2^{-N}<\varepsilon$. For each of the continuum many sequences $\alpha$ with $\alpha_n=0$ for $n\le N$, \Cref{lem:encoding}(2) and \Cref{prop:prescribed-corner}(3) give $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,S(D_\alpha))\le2^{-N}<\varepsilon$ in $S(E)$, and hence in $B(H)$, since the representation of $S(E)$ on $H$ is faithful. A set of cardinality continuum is not a union of fewer than continuum many countable sets, so these algebras $S(D_\alpha)$ fall into continuum many isomorphism classes. Choosing one algebra in each class, we obtain continuum many pairwise nonisomorphic algebras $\mathcal B\subset B(H)$ as in \Cref{thm:main}.
\end{proof}

%% file: sections/coronas.tex
\section{Coronas and approximate isomorphisms}
\label{sec:coronas}

For every $\varepsilon>0$, \Cref{thm:main} gives algebras $\mathcal B$ close enough to $\mathcal A$ in Kadison--Kastler distance to admit approximate isomorphisms $\mathcal A\to\mathcal B$ with error less than $\varepsilon$ (\Cref{lem:radial}). Vignati asked whether, within a class of unital separable C$^*$-algebras, such maps with sufficiently small error force isomorphism \cite[Question~5.8]{Vignati2022}. We use the following definition of McKenney and Vignati, for which Question~5.8 is their question~(Q2) \cite[(Q2) after Conjecture~3.3]{McKenney2021}.

\begin{definition}[{\cite[Definitions~3.1 and~3.2]{McKenney2021}}]
\label[definition]{def:approximate-isomorphism}
Let $A$ and $B$ be C$^*$-algebras and $\varepsilon>0$. A map $\phi\colon A\to B$, not necessarily linear, is an \emph{$\varepsilon$-isomorphism} if it maps contractions to contractions, if the suprema of
\begin{gather*}
\|\phi(\mu x+\nu y)-\mu\phi(x)-\nu\phi(y)\|,\qquad\|\phi(xy)-\phi(x)\phi(y)\|,\\
\|\phi(x^*)-\phi(x)^*\|,\qquad\bigl|\|\phi(x)\|-\|x\|\bigr|
\end{gather*}
over all contractions $x,y\in A$ and all $\mu,\nu\in\mathbb C$ with $|\mu|,|\nu|\le1$ are less than $\varepsilon$, and if for every contraction $z\in B$ there is a contraction $x\in A$ with $\|z-\phi(x)\|<\varepsilon$. The algebras $A$ and $B$ are \emph{$\varepsilon$-isomorphic} if there is an $\varepsilon$-isomorphism $A\to B$.
\end{definition}

Like \Cref{def:approximate-isomorphism}, the definition of Farah, Ghasemi, Vaccaro and Vignati tests scalar multiples and takes the approximate preimages in the unit ball \cite[Definitions~5.15 and~5.26]{Farah2025}. Vignati's own definition \cite[\S2.4]{Vignati2022} does neither. Its linearity condition tests only additivity, so the conjugate-linear $*$-isomorphism $x\mapsto(x^*)^{\mathrm{op}}$ of a C$^*$-algebra $A$ onto its opposite algebra $A^{\mathrm{op}}$ is an $\varepsilon$-isomorphism in Vignati's sense for every $\varepsilon>0$. Phillips and Viola constructed a unital separable simple exact C$^*$-algebra $A$ with $A\not\cong A^{\mathrm{op}}$ \cite[Proposition~5.5 and Theorem~5.6]{PhillipsViola2013}, and later uncountably many such algebras \cite{PhillipsViola2024}, so with Vignati's definition Question~5.8 already has a negative answer for this class. Vignati's definition also allows the approximate preimages to lie anywhere in the source. A map $\mathbb C\to M_2(\mathbb C)$ that agrees with the unital embedding except at the integers $3,4,\dots$, where its values form a dense sequence in the unit ball of $M_2(\mathbb C)$, has the required approximate preimages, and the remaining conditions involve it only at contractions and at sums of two contractions, all of modulus at most~$2$. Even $\mathbb C$ and $M_2(\mathbb C)$ are thus $\varepsilon$-isomorphic in Vignati's sense for every $\varepsilon>0$.

For approximate isomorphisms in the sense of \Cref{def:approximate-isomorphism}, we use the choice argument from the proof of \cite[Theorem~5.11]{Vignati2022} (cf.\ the remark after \cite[Definition~3.2]{McKenney2021}) and extend the choices radially.

\begin{lemma}
\label[lemma]{lem:radial}
Let $A$ and $B$ be C$^*$-algebras acting on the same Hilbert space, and let $\varepsilon>0$. If $d_{\mathrm{KK}}(A,B)<\varepsilon/4$, then there is an $\varepsilon$-isomorphism $A\to B$.
\end{lemma}

\begin{proof}
Fix $s$ with $d_{\mathrm{KK}}(A,B)<s<\varepsilon/4$, so that every contraction of either algebra lies within $s$ of a contraction of the other. For each $x\in A$ of norm one we choose a contraction $\phi(x)\in B$ with $\|x-\phi(x)\|<s$. Since the linearity condition of \Cref{def:approximate-isomorphism} evaluates $\phi$ at $\mu x+\nu y$, whose norm may be $2$, we extend these choices radially, putting $\phi(0)=0$ and $\phi(x)=\|x\|\,\phi(x/\|x\|)$ for the other nonzero $x\in A$, as in \cite[proof of Theorem~5.18]{Farah2025}. Then $\phi$ maps contractions to contractions, and
\begin{equation}
\label{eq:radial}
\|\phi(x)-x\|\le s\|x\|\qquad(x\in A).
\end{equation}
For contractions $x,y\in A$ and $\mu,\nu\in\mathbb C$ with $|\mu|,|\nu|\le1$, both $\phi(\mu x+\nu y)$ and $\mu\phi(x)+\nu\phi(y)$ lie within $2s$ of $\mu x+\nu y$ by \Cref{eq:radial}, because $\|\mu x+\nu y\|\le2$ and $|\mu|+|\nu|\le2$. Hence $\|\phi(\mu x+\nu y)-\mu\phi(x)-\nu\phi(y)\|\le4s$. For products, $\phi(xy)$ lies within $s$ of $xy$, and
\[
\|xy-\phi(x)\phi(y)\|\le\|(x-\phi(x))y\|+\|\phi(x)(y-\phi(y))\|\le2s,
\]
so $\|\phi(xy)-\phi(x)\phi(y)\|\le3s$. Both $\phi(x^*)$ and $\phi(x)^*$ lie within $s$ of $x^*$, and hence $\|\phi(x^*)-\phi(x)^*\|\le2s$. For the norm, $\bigl|\|\phi(x)\|-\|x\|\bigr|\le\|\phi(x)-x\|\le s$ by \Cref{eq:radial}. Finally, a contraction $z\in B$ lies within $s$ of a contraction $x\in A$, and then $\|z-\phi(x)\|<2s$. All these bounds are less than $\varepsilon$, because $4s<\varepsilon$.
\end{proof}

Given $\varepsilon>0$, \Cref{thm:main} provides continuum many pairwise nonisomorphic algebras $\mathcal B\subset B(H)$ in the class of unital separable simple exact C$^*$-algebras with $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B)<\varepsilon/4$. Since $d_{\mathrm{KK}}\le d^{\mathrm{cb}}_{\mathrm{KK}}$, \Cref{lem:radial} gives an $\varepsilon$-isomorphism from $\mathcal A$ to each of these algebras, although at most one of them is isomorphic to $\mathcal A$. With the approximate isomorphisms of \Cref{def:approximate-isomorphism}, Question~5.8 therefore has a negative answer for this class.

For the proof of \Cref{cor:corona} we recall Vignati's definition of algebraic triviality \cite[Definition~2.3]{Vignati2022}. Let $A$ and $B$ be C$^*$-algebras, let $a\in M(A)$ and $b\in M(B)$ be positive elements with $1-a\in A$ and $1-b\in B$, and let $\theta\colon\overline{aAa}\to\overline{bBb}$ be an isomorphism that extends to a strictly continuous isomorphism $\bar\theta\colon\overline{aM(A)a}\to\overline{bM(B)b}$. Since $\dot a=1$, the elements $axa$ and $x$ of $M(A)$ have the same image in $\mathcal Q(A)$. An isomorphism $\Psi\colon\mathcal Q(A)\to\mathcal Q(B)$ is algebraically trivial if, for some such $a$, $b$ and $\theta$, $\Psi(\dot x)$ is the image of $\bar\theta(axa)$ in $\mathcal Q(B)$ for every $x\in M(A)$, and two coronas are algebraically isomorphic if there is an algebraically trivial isomorphism between them.

\begin{proof}[Proof of \Cref{cor:corona}]
By \Cref{thm:main} we may fix $\mathcal A\subset B(H)$ and choose, for each $n\ge1$, a unital, separable, simple, exact C$^*$-algebra $\mathcal B_n\subset B(H)$ with $\mathcal B_n\not\cong\mathcal A$ and $d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B_n)<1/n$. Since $\mathcal A$ and the $\mathcal B_n$ are unital, the multiplier algebras of the separable $c_0$-direct sums $\bigoplus_n\mathcal A$ and $\bigoplus_n\mathcal B_n$ are the bounded products $\prod_n\mathcal A$ and $\prod_n\mathcal B_n$ \cite[\S2.2]{Vignati2022}, and the coronas of these sums are the reduced products $\prod_n\mathcal A/\bigoplus_n\mathcal A$ and $\prod_n\mathcal B_n/\bigoplus_n\mathcal B_n$.

The inclusions of the bounded products in $\prod_nB(H)$ embed the two reduced products in the quotient $\prod_nB(H)/\bigoplus_nB(H)$, since a sequence in either bounded product has zero image in this quotient exactly when the norms of its terms tend to $0$, that is, when it lies in the corresponding $c_0$-direct sum. Because $d_{\mathrm{KK}}(\mathcal A,\mathcal B_n)\le d^{\mathrm{cb}}_{\mathrm{KK}}(\mathcal A,\mathcal B_n)<1/n$, every sequence of contractions in either bounded product can be approximated by a sequence of contractions in the other with error less than $1/n$ in the $n$-th coordinate, and the given sequence and its approximation have the same image in the quotient. Every bounded sequence is a multiple of a sequence of contractions, so the two reduced products have the same image. The two embeddings therefore induce an isomorphism $\Psi$ of $\prod_n\mathcal A/\bigoplus_n\mathcal A$ onto $\prod_n\mathcal B_n/\bigoplus_n\mathcal B_n$ such that, for $a=(a_n)\in\prod_n\mathcal A$ and $b=(b_n)\in\prod_n\mathcal B_n$,
\begin{equation}
\label{eq:corona-graph}
\Psi(\dot a)=\dot b\quad\text{if and only if}\quad\lim_{n\to\infty}\|a_n-b_n\|=0.
\end{equation}

By \Cref{eq:corona-graph}, the pairs $(a,b)$ in the product of the unit balls of $\prod_n\mathcal A$ and $\prod_n\mathcal B_n$ with $\Psi(\dot a)=\dot b$ form the set
\[
\bigcap_{k\ge1}\,\bigcup_{j\ge1}\,\bigcap_{n\ge j}\,\bigl\{(a,b):\|a_n-b_n\|\le1/k\bigr\}.
\]
Let $e_n\in\bigoplus_m\mathcal A$ have the unit of $\mathcal A$ in the $n$-th coordinate and $0$ elsewhere. The strict seminorm $a\mapsto\|ae_n\|=\|a_n\|$ shows that evaluation at the $n$-th coordinate is continuous from the strict topology on $\prod_m\mathcal A$ to the norm topology, and likewise on $\prod_m\mathcal B_m$. Each condition $\|a_n-b_n\|\le1/k$ therefore defines a closed set for the product of the strict topologies. Hence the pairs of contractions $(a,b)$ with $\Psi(\dot a)=\dot b$ form a Borel set, and $\Psi$ is topologically trivial.

Finally, the summands $\mathcal A$ and $\mathcal B_n$ are unital and simple, so their only central projections are $0$ and $1$. By Vignati's characterization \cite[Proposition~5.3]{Vignati2022}, an algebraically trivial isomorphism between the two reduced products would be induced by isomorphisms from $\mathcal A$ onto the $\mathcal B_m$ along a bijection between cofinite sets of indices. Since no $\mathcal B_m$ is isomorphic to $\mathcal A$, the coronas of $\bigoplus_n\mathcal A$ and $\bigoplus_n\mathcal B_n$ are not algebraically isomorphic.
\end{proof}